\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={Boundary geometry and inverse recovery for product moments with prescribed means},pdfsubject={Product moments of disk-valued random variables},pdfkeywords={Product moments, support functions, inverse problems, convex geometry}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\theoremstyle{definition}
\title{Boundary geometry and inverse recovery for\\ product moments with prescribed means}
\author{Alexandr Martinevski\\
\small Independent Researcher, Lithuania\\
\small \href{mailto:math@a-martinevski.com}{\texttt{math@a-martinevski.com}}\\
\small ORCID: \href{https://orcid.org/0009-0000-4230-4414}{0009-0000-4230-4414}}
\date{26 December 2026}
\hypersetup{bookmarksopen=false,pdfdisplaydoctitle=true}
\AddToHook{env/thebibliography/begin}{\small}
\AddToHook{env/thebibliography/after}{\normalsize}
\AddToHook{cmd/thebibliography/after}{\raggedright\setlength{\itemsep}{0.5pt}\addcontentsline{toc}{section}{References}}
\begin{document}
\maketitle
\noindent\small\textbf{DOI:} \href{https://doi.org/10.5281/zenodo.25673778}{10.5281/zenodo.25673778}\normalsize\par\smallskip

\begin{abstract}
For $d\ge2$ complex disk-valued random variables with prescribed means
$r_j\in[0,1]$ after rotation, we study their attainable product means.
For the geometric and inverse statements below assume $0<r_j<1$.
We characterize membership by a scalar angle test and identify the unique
joint law at every nonunit boundary point. If $\sum_j\arccos r_j\ge\pi$, the body is the closed unit disk. Otherwise the support function in a neighborhood of its leftmost contact determines the unordered profile of means. For known $d$, its value and even derivatives through order $2d-2$ suffice, and this order is optimal. At the critical equality between the largest angle and the sum of the others, the positive contact is quartic in dimensions $d\ge3$. The proof relates physical phase laws to complex Gram paths, gives an angular bound by a spherical triangle inequality, and recovers the parameters from a rational function determined by the boundary. Each final product mean can be realized by scalar phases even though a prescribed path of intermediate means can fail to admit a joint law. On compact subsets of the indicated regimes, finitely many support values
at known directions give recovery with explicit powers of the window width,
including the transition to quartic contact. For an unknown axis in this
transition, we derive sharp asymptotic minimax constants for observations
on an entire shrinking window with deterministic error bounded in the
uniform norm. The imbalance is nonnegative and either known or confined
to a shrinking interval. In both cases the worst leading error
for the ordered angles occurs at the centred window, although the cost
of estimating the axis itself increases with small displacements.
\end{abstract}
\section{Introduction}
Knowing the separate means of bounded complex random variables leaves freedom in their joint law. If their means have first been rotated to be nonnegative, all values of the mean of their product form a compact planar body $M_d(r)$. For $Z_j=\exp(i\langle t_j,X_j\rangle)$ this is the range of rotated joint characteristic-function values when the marginal values at these frequencies are prescribed and the law is allowed to vary over feasible phase laws. A zero frequency forces the corresponding phase to equal one. Write $\alpha_j=\arccos r_j$, $S=\sum_j\alpha_j$ and $R=\prod_j r_j$.
For a fixed joint law $P$ of $X=(X_1,\ldots,X_d)$, with $r_j=|\varphi_{P_j}(t_j)|$, the pointwise defect
$\Delta_P(t)=\varphi_P(t)-\prod_j\varphi_{P_j}(t_j)$ has modulus $g_P(t)=|\Delta_P(t)|$, which equals $|w-R|$ for the resulting rotated moment $w$.
Thus $D_d(P)=\sup_t g_P(t)$ keeps $P$ fixed, whereas
$C_d=\sup_P D_d(P)$ is the global constant for $d\ge2$.
Here the law $\nu$ of $(Z_1,\ldots,Z_d)$ varies at prescribed means.
For $Z\sim\nu$, let $\Delta(Z)=\mathbb E\prod_j Z_j-\prod_j\mathbb E Z_j$.
Then $g(\nu)=|\Delta(Z)|=|w-R|$, and \cite[Theorem~2.1]{P01} gives
\[
 \mathcal C_d(r)=\max_{w\in M_d(r)}|w-R|=R-\cos(\min\{S,\pi\}).
\]
The two deficits $\delta_{\mathrm{univ}}(\nu)=C_d-g(\nu)$ and
$\delta_{\mathrm{fix}}(\nu)=\mathcal C_d(r)-g(\nu)$ concern distances
from the origin after translation by $-R$. The outer inclusion in the disk recursion and rigidity
at the profile maximum for $d\ge3$, $0<r_j<1$, $S\le\pi$ are proved in
\cite[Section~2 and Proposition~4.4]{P01}. We ask for the entire body,
its extremizing joint laws, and what the shape retains about the individual means.

The answer singles out the leftmost support. For known $d$ and $0<r_j<1$, its value and finitely many derivatives there recover the unordered list of means, including multiplicities, whenever $S<\pi$. For $d\ge3$, at and beyond the threshold an entire family of profiles gives the same body. In the forward direction the same angular construction decides which phase is possible at any specified modulus. Its equality law accounts for attainability, and the triangle inequality for an antipodal path proves optimality even among laws supported on arbitrarily many points.

The disk kernel is classical. Write $t(z)=\sqrt{1-|z|^2}$ locally for its radius factor.
For $\lambda>0$, the point-mass convolution sends $x,y$ to the law of
$xy+t(x)t(y)U$ with density $\lambda(1-|u|^2)^{\lambda-1}/\pi$ for $U$
on the unit disk with respect to area. In Kanjin \cite[(1), pp.~105--106]{Kanjin}
the translation has centre $\bar x y$ and the convolution uses the translation
by $\bar x$. The rank-one parameter of R\"osler and Voit
\cite[Example 3.6 and Theorem 4.4]{RV} is $p=\lambda+1>1$.
Associativity and commutativity already imply order independence of the
iterated supports. As $\lambda\downarrow0$, $|U|^2$ with law
$\operatorname{Beta}(1,\lambda)$ tends to one in probability and the angular
law stays uniform. At this limit the support of an individual kernel is the
boundary circle, possibly degenerated to a point. We work with the filled disk for $\lambda>0$.
We identify its iterated support with attainable final moments and describe
the joint phase laws over the boundary.

For the difference between scalar phase liftings and general Hermitian correlation matrices see Jarre et al.\ \cite{Jarre} and Sinjorgo et al.\ \cite{SSA}. The equality in Theorem~\ref{thm:cycle} concerns the projection onto the edges of a cycle. Related exactness results of Sojoudi and Lavaei
\cite[Theorems 2--4]{SL} impose conditions on edge weights or cycles.
The real signed analogue of rigidity at a tight odd cycle appears in
Tanigawa \cite[Lemma 4.3]{Tanigawa}. For a $3\times3$ correlation matrix of rank two with all off-diagonal moduli below one, uniqueness of its toroidal decomposition follows from Girard et al.\ \cite[Thm.~9, Props.~12--13 and Lemma~15]{Girard}. This gives the complete-matrix base case for two random phases. For longer cycles the data specify only the edges. At nonunit boundary points
the proof below forces the intermediate products and the joint phase law. The three-edge unit-phase inequality is also the three-state Gram determinant inequality of Bong et al.\ \cite[(4)]{Bong}. Brehm \cite{Brehm} gives the invariant ranges for triangles in complex projective spaces. The circumcircle construction in Theorem~\ref{thm:aperture} uses classical cyclic-polygon geometry \cite{KSS}. In the spherical model, area maximization for fixed sides likewise leads to cyclic polygons. See Schlenker \cite[\S4]{Schlenker}. For a closed projective polygon of perimeter below $\pi$ in the Fubini--Study normalization of curvature at most four, the angular bound also has a classical interpretation. Spherical majorization \cite{Reshetnyak} supplies a nonexpanding filling. The geometric phase is twice the signed symplectic area in this normalization \cite{Rabei}. Bounding that integral by the area of the comparison polygon and maximizing over spherical polygons with the given sides leads to the cyclic extremum in the balanced regime. The comparison sphere is a projective line, where equality is attained. The proof below uses an antipodal path to obtain the bound directly in every dimension and to exhibit the attaining probability law. It does not require the area comparison.

Mel\'anov\'a, Sturmfels and Winter \cite[Prop.~24]{MSW} prove injectivity for nonnegative profiles from $d$ distinct positive-integer power sums, up to permutation. Here the observations are derivatives of a planar support function. They yield $d-1$ odd power sums and the sum of the angles. The finite identification result below treats those data and determines the least order of the observed derivatives.

There is also a conditional quantum interpretation. Given a chain of pure-state vectors, fix the moduli $r_j$ of the consecutive overlaps and choose phases to make the overlaps real. Closing the chain gives a Bargmann invariant in $(\prod_j r_j)\overline{M_d(r)}$, in the convention of Section~\ref{sec:forward}. Three complex dimensions suffice: to add a unit vector with overlap $r$ with the last vector $v$, write it as $rv+\sqrt{1-r^2}\,e$ with $e$ a unit vector perpendicular to $v$. In complex dimension three the overlap of $e$ with the component of the initial vector perpendicular to $v$ ranges over its full disk, including when this component is zero. The unrestricted ranges studied by Pratapsi et al.\ \cite{PGNG} and Xu \cite{Xu} allow the prescribed overlaps themselves to vary. In the probabilistic problem the equality law refers to the joint distribution of phases.

Section~\ref{sec:forward} proves the cycle representation and uniqueness of the nonunit source. Theorems~\ref{thm:regimes} and~\ref{thm:aperture} describe the angular sections, and Section~\ref{sec:four} gives a four-coordinate construction indexed directly by the normal. Section~\ref{sec:inverse} proves sharp inverse recovery. Section~\ref{sec:critical} treats the degenerate contact at unit modulus. Section~\ref{sec:finite} treats finite measurements and loss of precision.
Section~\ref{sec:axis} gives the sharp asymptotic cost of recovering
both the axis and the profile. A repeated angle leads to a comparison
of two real levels of a monic polynomial. Appendix~\ref{app:bands}
relates this comparison to a spectral band inequality.
Section~\ref{sec:window} shows how the displacement of the observation
window affects each cost.

\section{From a joint law to a chain of disks}
\label{sec:forward}

Write $\mathbb T=\{z\in\mathbb C:|z|=1\}$ and $\overline{\mathbb D}=\{z\in\mathbb C:|z|\leq1\}$. For $0\le r_j\le1$ let
\[
 M_d(r_1,\ldots,r_d)
 =\left\{\mathbb E\prod_{j=1}^dZ_j:
          |Z_j|\le1\ \text{a.s.},\ \mathbb E Z_j=r_j\quad (1\le j\le d)\right\}.
\]
All joint laws are allowed. Weak compactness of probability measures on the compact polydisk, and linearity in the law, make this a compact convex subset of the plane. A prescribed complex mean can be made nonnegative by rotating its coordinate, with the corresponding rotation of the product. A coordinate of mean one is identically one and can be removed. We use $u\cdot v=\Re(\bar u v)$ on the plane and $\langle u,v\rangle=\sum_j u_j\bar v_j$ for complex Gram matrices. A unit normal $n=e^{i\psi}$ defines $h(\psi)=h_r(n)=\max_{w\in M_d(r)}n\cdot w$.

A chain of pair correlations is easy to describe through Gram matrices, but
a positive semidefinite completion need not itself be a law of scalar
phases. Projecting onto the cycle edges is the key restriction: the proof
must show that no additional observable values are introduced.

\begin{theorem}[Complex cycle projection]\label{thm:cycle}
For a simple cycle on $N\ge3$ vertices, orient its edges cyclically and read subscripts modulo $N$. Then
\[
 \big\{(X_{j,j+1})_j:X=X^*\succeq0,\ X_{jj}=1\big\}
 =
 \operatorname{conv}\big\{(q_j\bar q_{j+1})_j:q\in\mathbb T^N\big\}.
\]
In particular, for $d\ge2$,
\begin{equation}\label{eq:path-completion}
 M_d(r)=\big\{X_{0d}:X=X^*\succeq0,\ X_{jj}=1,\
                 X_{j-1,j}=r_j\ (1\le j\le d)\big\}.
\end{equation}
\end{theorem}
\begin{proof}
For the first assertion the right side is contained in the left. Each real linear functional of the displayed edge entries can be written as $\operatorname{tr}(AX)$ for a Hermitian matrix $A$ supported on those edges. If any edge coefficient vanishes, the remaining edges form paths. Scalar phases chosen successively along each path maximize all its edge terms separately.

Suppose that every edge coefficient is nonzero and factor a maximizing $X$ as $VV^*$, with $V\in\mathbb C^{N\times N}$ and unit rows $v_j$. Maximizing over such rows is an optimization on a product of spheres in a real Euclidean space. The derivative in a variation $W$ of $V$ is $2\Re\operatorname{tr}(W^*AV)$, so rowwise stationarity gives
\[
                  AV=\operatorname{Diag}(\lambda_j)V,\qquad \lambda_j\in\mathbb R .
\]
A diagonal unitary change of coordinates makes the path entries $A_{01},\ldots,A_{N-2,N-1}$ real and nonzero. This transformation preserves the unit-row condition and carries scalar phase configurations into scalar phase configurations.

If the closing entry is real as well, the inner path rows of the last display express every $v_j$ as a \emph{real} linear combination of $v_0$ and $v_1$. Their real span, with the inner product $\Re\langle\cdot,\cdot\rangle$, embeds isometrically into $\mathbb R^2\simeq\mathbb C$. Under this embedding unit rows become scalar phases and all real parts of their Gram entries are preserved. Since $A$ is now real, the value of the objective is preserved.

If the closing entry is nonreal, let $\mathcal H=\operatorname{Diag}(\lambda_j)-A$. A vector in $\ker\mathcal H$ is determined by its first two entries by the same path recurrence. If the kernel had complex dimension two, there would be a kernel vector with entries $u_0=0$, $u_1=1$. The inner path rows would give real $u_2,\ldots,u_{N-1}$. The imaginary part of row zero would then give $u_{N-1}=0$, and its real part would give $\mathcal H_{01}=0$, a contradiction. Thus $\mathcal H V=0$ implies $\operatorname{rank}V=1$. A positive matrix of rank one and unit diagonal is $qq^*$ for scalar phases $q_j$. Equality of support functions in every real linear direction proves the equality of the two compact convex sets.

To prove \eqref{eq:path-completion}, one may first replace each disk variable, conditionally independently given the input vector, by a circle variable of the same conditional mean. For $z=\rho e^{i\chi}$ use the values $\pm e^{i\chi}$ with weights $(1\pm\rho)/2$ and fix $\chi=0$ at the origin. Every first mean and the product mean are preserved. For a circle law set $q_0=1$ and $q_j=\overline{Z_1\cdots Z_j}$. The matrix $\mathbb E(qq^*)$ has the required entries. Conversely the cyclic edge projection of every matrix in \eqref{eq:path-completion} is a mixture of scalar phase configurations by the first assertion. On each configuration put $Z_j=q_{j-1}\bar q_j$. Then $\prod_jZ_j=q_0\bar q_d$. The closing oriented edge in the cyclic projection is its conjugate.
\end{proof}

This permits us to compute the attainable moments using Gram paths while
keeping the scalar-law interpretation.

At one step of a Gram path, the projection perpendicular to the current
vector controls exactly the possible next overlaps. The resulting disk is
the natural recursion, and its invariances must be checked before using it
as a membership test.

\begin{theorem}[Disk recursion and regularity]\label{thm:disk}
Put $s_r=\sqrt{1-r^2}$ and $t(z)=\sqrt{1-|z|^2}$. For a subset $K\subseteq\overline{\mathbb D}$ define
\[
 \Phi_r(K)=\bigcup_{z\in K}\{w:|w-rz|\le s_r t(z)\}.
\]
Then $M_d(r)=\Phi_{r_d}\cdots\Phi_{r_1}(\{1\})$. The maps $\Phi_a$ and $\Phi_b$ commute on arbitrary subsets of the disk. When at least two coordinates remain after removing means equal to one, $M_d(r)$ has interior, is strictly convex and has a $C^1$ boundary.
\end{theorem}
\begin{proof}
For a Gram path with current endpoint correlation $z$, last edge $r$, and new endpoint correlation $w$, positivity of the final three-vertex Gram matrix is equivalent to
\begin{equation}\label{eq:last-disk}
                  |w-rz|^2\le(1-r^2)(1-|z|^2).
\end{equation}
Indeed these are the determinant condition and the given two-point bounds. The inequality itself implies $|w|\le1$ by Cauchy--Schwarz. To extend a Gram path, identify the spans of the common pair of vectors in the old path and the new triangle by their Gram isometry, and place the two remaining orthogonal complements in a direct sum. This argument also covers a linearly dependent common pair. Apply \eqref{eq:path-completion} and start at $z=1$. The extension concerns attainable moments. Choosing a specific old law imposes additional constraints.

For commutation it suffices to work with a singleton $\{z\}$, since these maps distribute over unions. The relation \eqref{eq:last-disk} is symmetric in $z,w$ after expansion. Hence a two-step path from $z$ to $w$, first using $b$ and then $a$, exists exactly when the two disks of centers $bz,aw$ and radii $s_b t(z),s_a t(w)$ intersect. For $|z|,|w|\le1$ this says
\[
 |w|^2+|z|^2+a^2+b^2-2-2ab\Re(\bar zw)\le 2s_a s_b t(z)t(w),
\]
by squaring the comparison of the center distance to the sum of the radii. The displayed criterion is symmetric in $a,b$.

For a last mean $r<1$, maximization in direction $n$ reduces to
\begin{equation}\label{eq:disk-support}
 \max_{z\in K}\big[r(n\cdot z)+s_r t(z)\big],
 \qquad w=rz+s_r t(z)n,\qquad K=M_{d-1}.
\end{equation}
The function $t$ is strictly concave on the closed disk, as follows by taking a strict convex combination of two distinct points of the upper unit hemisphere in $\mathbb R^3$. Thus the maximizing $z$ and the support point $w$ are unique. If at least one earlier mean is also less than one, independent phase variables give a point of $K$ strictly inside the disk. The maximizing $z$ then satisfies $|z|<1$: a step of length $O(\varepsilon)$ from a point of modulus one towards the interior-disk point increases the square-root term by an amount of order $\sqrt\varepsilon$. Thus the disk in \eqref{eq:disk-support} has positive radius. It lies in $M_d$ and is tangent at $w$, forcing any supporting line of $M_d$ at $w$ to have its same normal. A compact planar convex body with a unique support point in each direction is strictly convex. A unique normal at every boundary point gives a $C^1$ boundary (in local convex-graph coordinates, the derivative exists everywhere and is continuous by monotonicity). A positive-radius disk supplies interior.
\end{proof}

The recursion supplies the forward model from which both boundary and
inverse questions start.

\paragraph{Direct construction of a phase law.}
Here is an independent proof of the reverse inclusion in the disk recursion.
Delete means equal to one. We induct on the number of means, realizing each
support point in direction $n$ by phases whose product lies almost surely on
the supporting line. For one mean use the chord of the unit circle through
that mean perpendicular to $n$ and choose its barycentric weights.

In \eqref{eq:disk-support} let $z$ maximize the expression on the preceding
body. As above, $|z|<1$. Put $s=s_r$ and
\[
 v=rn-\frac{s}{t(z)}z,\qquad
 Z_d=r+\frac{sn}{t(z)}(\overline Y-\bar z),
 \qquad Y=\prod_{j<d} Z_j .
\]
When the gradient $v$ is nonzero it supports the preceding body at $z$.
Use the inductive law with product $Y$ of mean $z$ satisfying
$v\cdot(Y-z)=0$ almost surely. When $v=0$, take any preceding phase law
with this mean, available by convexity and the induction hypothesis.
In either case $\mathbb E Z_d=r$ and $\mathbb E(YZ_d)=w=rz+s t(z)n$.
Expansion using $|Y|=1$ gives
\[
 |Z_d|^2-1=\frac{2s}{t(z)}v\cdot(Y-z)=0,\qquad
 n\cdot(YZ_d-w)=v\cdot(Y-z)=0.
\]
At $v=0$ this simply appends $n\bar Y$. The phase moments form a compact
convex set. Cauchy--Schwarz gives the disk inclusion for arbitrary laws,
and the construction attains every support value of the union. Hence
that union equals the phase moment set. In particular every final mean is
attainable without prescribing a predecessor.

\paragraph{A forbidden path.}
Take three means $r=\sqrt3/2$. The path
$z_1=r$, $z_2=1/2$, $z_3=\sqrt3(1+i)/4$ saturates both disk inequalities.
The first equality forces $Z_2=2r-\bar Z_1$ and both moduli equal to one,
so $Z_1=Z_2=e^{\pm i\pi/6}$ with equal weights. Thus
$Y=Z_1Z_2=1/2\pm i\sqrt3/2$. The second equality would require
\[
 Z_3=r+\frac{i}{\sqrt3}(\bar Y-1/2)=r\pm1/2,
\]
which leaves the disk with probability $1/2$. The endpoint is attainable
with another predecessor. In fact compactness excludes a relative
neighbourhood of this pair of prescribed moments.

The disk recursion describes observable values, but not the law realizing
them. At a nonunit boundary the support condition forces equality in the
intermediate disk steps, which is the mechanism for recovering the source
law.

\begin{theorem}[Rigidity of the observable law]\label{thm:source}
Let $d\ge2$ and $0\le r_j<1$. Every $w\in\partial M_d(r)$ with $|w|<1$ has a unique realizing law on the closed polydisk. It has two atoms on $\mathbb T^d$ with positive weights. The atoms differ in every coordinate. The Gram completion in \eqref{eq:path-completion} is also unique and has rank two.
\end{theorem}
\begin{proof}
Choose a supporting normal $n$ at $w$, and take a torus realization, available by Theorem~\ref{thm:cycle}. Set $Y=Z_1\cdots Z_{d-1}$, $z=\mathbb E Y$, and $r=r_d$. Cauchy--Schwarz for the centered variables gives \eqref{eq:last-disk} for $w=\mathbb E(YZ_d)$. Attainment in \eqref{eq:disk-support} forces the unique predecessor $z$, $|z|<1$, and equality in that inequality. Hence
\begin{equation}\label{eq:affine-source}
 Z_d=r+\beta(\bar Y-\bar z)\quad\text{a.s.},\qquad
 \beta=\frac{w-rz}{1-|z|^2},\qquad |\beta|=\frac{s_r}{t(z)}>0 .
\end{equation}

For $d=2$, write $a=r_1$ and $C=r-\beta a$, so that $Z_2=C+\beta\bar Z_1$. If $C=0$, unit modulus forces $|\beta|=1$ and $Z_1Z_2=\beta$, contrary to $|w|<1$. Thus $C\beta\ne0$. From $|Z_2|=1$ and $|Z_1|=1$, $Z_1$ lies on the line
\[
 2\Re(\bar C\beta\,\bar Z_1)=1-|C|^2-|\beta|^2 .
\]
Its mean $a$ is strictly inside the unit disk and lies on the line. There are exactly two circle intersections. There is exactly one probability measure on them with mean $a$. Equation~\eqref{eq:affine-source} gives distinct values of $Z_2$ at these intersections.

For $d\ge3$, the preceding $M_{d-1}$ has interior. The unique free maximizer of the objective in \eqref{eq:disk-support} on the whole disk is $rn$, as is seen by taking the real scalar product of unit vectors $(rn,s_r)$ and $(z,t(z))$ in $\mathbb R^3$. It gives $w=n$. Since $|w|<1$, the maximizing $z$ must be on $\partial M_{d-1}$: otherwise stationarity at $z$ and strict concavity would make it the free maximizer. The induction hypothesis fixes the law of $(Z_1,\ldots,Z_{d-1})$. Its two products $Y$ differ since $|z|<1$. Equation~\eqref{eq:affine-source} fixes $Z_d$ and makes its two values distinct. This proves the assertion for torus laws.

To return to disk laws apply the conditional phase replacement in Theorem~\ref{thm:cycle}. Almost every conditional output law is a product measure supported on the same two atoms. Such a product measure must be a point mass: the events of choosing the first atom in two different coordinates coincide and are independent, forcing their probability $p$ to satisfy $p=p^2$. Its coordinate means are the original disk values. Thus the original law is the same torus law.

Finally, in any Gram completion the preceding correlation equals the unique $z$ in \eqref{eq:disk-support}. The final triangle saturates \eqref{eq:last-disk}, so its last vector lies in the span of the initial and penultimate vectors, which are independent because $|z|<1$. Its two prescribed inner products uniquely fix its coefficients in that span. For $d=2$ the entire matrix is the triangle itself. The same induction at the predecessor now fixes the whole completion in every dimension and shows it has rank two.
\end{proof}

This distinguishes rigidity of the observable joint law from a general claim
about all Gram completions.

Uniqueness here concerns the joint law of the observed coordinates. If $Z_j=e^{it_jX_j}$, distinct lifts of the phases through the periodic maps may give the same law of $Z$. Nor does Theorem~\ref{thm:source} require uniqueness at all points of modulus one. For example, for $M_2(a,a)$, $0<a<1$, every law $(V,\bar V)$ with $V\in\mathbb T$ and $\mathbb E V=a$ gives the point $1$.

Three means permit elimination of the intermediate overlap without iterating
a long chain. The resulting disk inequality is a useful exact test and a
building block for four means.

\begin{proposition}[Three means]\label{prop:three}
For $a,b,c\in[0,1]$ let $R=abc$, $Q=a^2+b^2+c^2$, $K=s_a s_b s_c$. Then
\begin{equation}\label{eq:three-body}
 M_3(a,b,c)=
 \{z:|z|\le1,\quad |z|^2-2R\Re z+Q-2-2Kt(z)\le0\}.
\end{equation}
For $a,b,c\in(0,1)$, the unit phases $e^{i\psi}$ in this body satisfy $2R\cos\psi\ge Q-1$.
\end{proposition}
\begin{proof}
The intermediate correlation $y$ must belong to both
$|y-ab|\le s_as_b$ and $|y-cz|\le s_c t(z)$, by \eqref{eq:last-disk} and its symmetry. These disks intersect if and only if $|ab-cz|\le s_as_b+s_ct(z)$. Squaring gives \eqref{eq:three-body}. On the unit circle $t(z)=0$.
\end{proof}

It gives a concrete algebraic realization of the general disk geometry.

\section{Circular sections and the disk threshold}
Membership at a specified radius depends on how much angular motion is
available along the path. The sum of the angles and the largest angle
measure the two possible obstructions, closure and dominance.

\begin{theorem}[Four geometric regimes]\label{thm:regimes}
Suppose $d\ge2$ and $0<\alpha_j=\arccos r_j<\pi/2$. Put $S=\sum_j\alpha_j$ and $m=\max_j\alpha_j$. At each positive radius the admissible arguments form an empty set, a centered closed arc, or the entire circle. At radius one the alternatives are
\[
\begin{array}{c|c}
 S\ge\pi & M_d(r)=\overline{\mathbb D}\\
 2m<S<\pi & \{e^{i\psi}:|\psi|\le\Psi\},\quad 0<\Psi<\pi\\
 2m=S & \{1\}\\
 2m>S & \varnothing .
\end{array}
\]
Here and below angles on a centered arc are taken in $[-\pi,\pi]$.
\end{theorem}
\begin{proof}
Start at the positive point $1$ and apply the disk recursion. With the radius of the old endpoint and that of the new endpoint both fixed and positive, the disk inequality allows an empty set, a centered interval of angular differences, or every difference. Adding two centered intervals modulo $2\pi$ gives another centered arc or a full circle. Taking unions over the old radius preserves this property, and compactness includes the endpoints. An old radius zero contributes either all angles or none.

For a real spherical path with successive lengths $\alpha_1,\ldots,\alpha_j$, its possible endpoint distances from the initial vector form exactly
\[
 I_j=[\max(0,2m_j-S_j),\ \min(\pi,S_j)],
 \qquad S_j=\sum_{\ell\le j}\alpha_\ell,\quad m_j=\max_{\ell\le j}\alpha_\ell .
\]
Indeed from distance $t$ a step of length $\alpha$ gives all distances between $|t-\alpha|$ and $\pi-|\pi-\alpha-t|$ by varying its azimuth on the ordinary two-sphere. The union over $t\in I_j$ is connected by continuity. Its endpoints are the distance of $\alpha$ to $I_j$ and $\pi$ minus the distance of $\pi-\alpha$ to $I_j$. These give the claimed formula by induction, since the lower endpoint of $I_j$ is less than $\pi/2$. Real paths give attainable real Gram correlations $\cos t$. Conversely a complex path has the same real spherical step lengths on replacing its inner product by its real part, so these are also the extreme values of $\Re w$. The real interval of $M_j$ has exactly these endpoints. For $j\ge2$, each point strictly between them lies in the planar interior. A supporting line there would have to contain the real interval. Symmetry in that line would force the body to have empty interior, contradicting Theorem~\ref{thm:disk}.

For a unit $n$, torus realization gives the equivalence
\begin{equation}\label{eq:unit-remove}
 n\in M_d(r)\quad\Longleftrightarrow\quad
 r_dn\in M_{d-1}(r_1,\ldots,r_{d-1}).
\end{equation}
Indeed if a product of disk variables has mean $n$ it equals $n$ almost surely and all its factors are unit phases. Its last factor equals $n\overline{\prod_{j<d}Z_j}$. Conversely append this factor to any torus realization of $r_dn$.

If $S\ge\pi$ the real endpoint $-1$ is attainable. The centered unit section and convexity then give the whole disk. If $S<\pi$ the real spherical bound excludes $-1$. To settle the positive end, place a largest angle last. If $2m>S$ the other angles sum to less than $m$. Their real endpoint correlations all exceed $\cos m$, ruling out $r_dn$ for every $n$. For $2m=S$ the corresponding lower real bound is $\cos m$ and equality is attained, so only $n=1$ qualifies. Under strict balance the preceding real distance interval has $m$ in its interior: its upper endpoint exceeds $m$, and its lower endpoint is strictly less than $m$. Strict balance requires $d\ge3$. Hence $r_d$ is in the planar interior of the preceding body, which admits $r_dn$ for an open neighborhood of $n=1$.
\end{proof}

The regimes identify when an angular boundary has to be computed and when a
whole circle is feasible.

At unit product modulus the product phase is deterministic, so the final
coordinate can be recovered from the preceding product. The remaining
question is whether the preceding value lies on its boundary or in its
interior.

\begin{corollary}[Sources at a unit value]\label{cor:unit-sources}
For $d\ge3$ and interior means, if $r_dn$ is on the preceding boundary its unique two-point law determines the entire source. If $r_dn$ is in the preceding interior, the set of sources contains affine families of every finite dimension.
\end{corollary}
\begin{proof}
Use \eqref{eq:unit-remove} and Theorem~\ref{thm:source} at the boundary.
For $z=r_dn$ in the interior, fix a torus law for coordinates
$2,\ldots,d-1$ with the required means and let $q$ be its product mean.
For any integer $L\ge0$, choose $L+1$ distinct points $e_i$ on the
open upper semicircle.
For each $i$, take the chord through $e_i$ and $r_1$ and give its two
endpoints the unique positive weights with mean $r_1$. Its other
endpoint lies in the lower half-plane. Taking this first coordinate
independently of the fixed law gives a law $\rho_i$ with product mean $r_1q$.
For sufficiently small $0<\epsilon<1$ the point
$(z-\epsilon r_1q)/(1-\epsilon)$ still lies in the preceding body.
Let $\sigma$ be a torus law realizing that point.
The mixtures $(1-\epsilon)\sigma+\epsilon\sum_i c_i\rho_i$ realize $z$
for all nonnegative $c_i$ summing to one. The mass of $Z_1=e_i$,
after subtraction of the common contribution from $\sigma$, is
$\epsilon c_i\rho_i(Z_1=e_i)$. Thus the weights are recovered uniquely.
Appending the forced last factor preserves this affine injection,
since projection onto the first $d-1$ coordinates recovers each mixture.
\end{proof}

This reduces the unit-source problem to the lower-dimensional body.

In particular, at $S=\pi$ the source over $-1$ is unique for interior
means. After deletion of the last coordinate, the target $-r_d$ is the
leftmost contact since $\cos(\pi-\alpha_d)=-r_d$. For $S>\pi$ it lies
strictly between the two real endpoints, so the same point $-1$ admits
affine families of sources of every finite dimension.

\subsection{Exact angular aperture in arbitrary dimension}
\label{sec:aperture}
For $d\ge2$ and $0<\alpha_j=\arccos r_j<\pi/2$, set
$S=\sum_j\alpha_j$, choose an index $j_*$ of a largest angle, and put
$b_j=\sin\alpha_j$, $b_*=b_{j_*}$. The regime tests of
Theorem~\ref{thm:regimes} leave one aperture to compute. Use angles
$-\pi\le\psi\le\pi$ throughout.

In the balanced regime the endpoint angle is governed by a closed cyclic
configuration with the prescribed sides. A common circumradius and the
appropriate minor or major arcs yield a scalar closure equation, avoiding an
optimization over complete paths.

\begin{theorem}[Aperture of the unit locus]\label{thm:aperture}
Suppose $2\alpha_{j_*}<S<\pi$. For $b_*\le y\le1$ put
$u_j(y)=\arcsin(b_j/y)\in(0,\pi/2]$. Define $y$ and $\omega_j$ by the
following alternatives.
\begin{enumerate}
\item If $\sum_j u_j(b_*)\ge\pi$, use the unique $y\in[b_*,1)$ solving
$\sum_j u_j(y)=\pi$ and set $\omega_j=u_j(y)$ for every $j$.
\item If $\sum_j u_j(b_*)<\pi$, use the unique $y\in(b_*,1)$ solving
$u_{j_*}(y)=\sum_{j\ne j_*}u_j(y)$. Set
$\omega_{j_*}=\pi-u_{j_*}(y)$ and $\omega_j=u_j(y)$ for $j\ne j_*$.
\end{enumerate}
In both cases put
\begin{equation}\label{eq:aperture}
 \eta=\sqrt{1-y^2},\qquad
 \phi_j=\arg(\cos\omega_j+i\eta\sin\omega_j)\in(0,\pi),
 \qquad \Psi=\pi-\sum_j\phi_j .
\end{equation}
Then $0<\Psi<\pi$ and the unit locus of $M_d(r)$ is exactly
$\{e^{i\psi}:|\psi|\le\Psi\}$.
\end{theorem}

The two equations for $y$ are the classical circumcircle construction
for a Euclidean cyclic polygon with side lengths $b_j$. The number $y$ is the diameter and $2\omega_j$ are the consecutive central angles. In the
second case the longest side intercepts the major arc. For the classical
construction see \cite{KSS}. The role of these equations here is to
produce a physical law saturating an angular bound for \emph{all}
joint laws with prescribed means.

\begin{proof}
At $y=1$ the sum of the $u_j$ equals $S<\pi$. In the first case,
continuity and strict decrease give the stated root, including
$y=b_*$ in the equality case. In the second case $j_*$ is unique
and the ratios $u_j/u_{j_*}$ decrease strictly as $x=b_*/y$ increases.
Indeed $u_j/u_{j_*}=\arcsin(kx)/\arcsin x$ for $k=b_j/b_*<1$, and
the logarithmic derivative with respect to $\log x$ of $\arcsin x$ is
$\tan v/v$ with $v=\arcsin x$, strictly increasing for $0<v<\pi/2$.
The sum of these ratios over $j\ne j_*$ exceeds one at $y=1$ by strict
balance and is below one at $y=b_*$ by the second-case hypothesis.
Thus there is exactly one root. In each case $0<\eta<1$,
$\sum_j\omega_j=\pi$ and
\[
 |\cos\omega_j+i\eta\sin\omega_j|=r_j,\qquad
 r_j\cos\phi_j=\cos\omega_j .
\]

For acute $u$, write $F(u)=\arctan(\eta\tan u)$ and set $F(\pi/2)=\pi/2$.
In the first case $\phi_j=F(\omega_j)\le\omega_j$ with strict
inequality for each acute angle. There is at least one such angle.
In the second case
$\Psi=F(u_{j_*})-\sum_{j\ne j_*}F(u_j)>0$. Indeed $F(0)=0$ and
$F'(u)=\eta/(\cos^2u+\eta^2\sin^2u)$ increases strictly on
$(0,\pi/2)$, so $F$ is strictly superadditive for positive arguments
of sum below $\pi/2$. This proves $0<\Psi<\pi$ in both cases.

Take the two configurations
$Z^{\pm}_j=e^{-i\phi_j}e^{\pm i\omega_j}$ with probabilities
$(1\pm\eta)/2$. They have means $r_j$ and both products equal
$-e^{-i\sum\phi_j}=e^{i\Psi}$. To bound every possible unit phase,
suppose a Gram path of unit vectors $v_0,\ldots,v_d$ attains
$e^{i\psi}$ with $\Psi<\psi\le\pi$. Under our convention
$v_d=e^{-i\psi}v_0$. Set $\phi'_j=(\pi-\psi)\phi_j/(\pi-\Psi)$
and rotate each $v_j$ by $e^{-i\sum_{l\le j}\phi'_l}$, starting
with $v_0$ unchanged. The resulting path has antipodal endpoints.
Its consecutive spherical distances in the underlying real Hilbert
space satisfy
\[
 \arccos(r_j\cos\phi'_j)<\arccos(r_j\cos\phi_j)=\omega_j.
\]
Their sum is strictly below $\pi$, contradicting the spherical
triangle inequality. Conjugation gives the other endpoint. The
centered circular-section property in Theorem~\ref{thm:regimes} fills
the arc between them.
\end{proof}

The aperture determines the angular constraint at unit modulus and can also
be used for smaller radii.

A point inside the unit disk may be converted into a unit-locus question by
appending an overlap with that modulus. This extra angle closes the path and
makes the aperture criterion applicable.

\begin{corollary}[Membership of every interior-disk point]\label{cor:all-membership}
For $0<\rho<1$ and $n\in\mathbb T$, membership of $\rho n$ in $M_d(r)$
is decided by the unit-locus test for the $d+1$ means $(r_1,\ldots,r_d,\rho)$.
More explicitly, append $\arccos\rho$ to the angle list and denote
its sum and maximum by $S'$ and $m'$. For $S'\ge\pi$ every $n$ is
allowed. For $S'<\pi$, $2m'>S'$ gives the empty set of directions
and $2m'=S'$ gives only $n=1$. For $2m'<S'<\pi$ use
\eqref{eq:aperture} for the appended list. Finally $0\in M_d(r)$ if
and only if $S\ge\pi/2$.
\end{corollary}
\begin{proof}
The assertion for $\rho>0$ is \eqref{eq:unit-remove} applied to
$M_{d+1}$, followed by Theorems~\ref{thm:regimes} and~\ref{thm:aperture}.
For $S\ge\pi$ the full disk occurs. For $S<\pi$, the spherical triangle
inequality gives $\Re w\ge\cos S$ throughout $M_d(r)$, and the real
point $\cos S$ is attained by equal weights on
$(e^{i\alpha_j})_j$ and its conjugate. Independent coordinates give
the positive real point $\prod_j r_j$. Convexity proves the last claim.
\end{proof}

Thus the same scalar geometry decides interior-disk membership, not only
membership on the unit circle.

\subsection{From a circular section to its supporting normal}
Fix an interior profile $r=(r_1,\ldots,r_d)$ and append
$r_{d+1}=\rho\in(0,1)$. Suppose that the augmented angles are strictly
balanced and have sum less than $\pi$. Use
$y,\eta,\omega_j,\phi_j$ from Theorem~\ref{thm:aperture} for this list,
write $\Psi=\Psi(\rho)$, and put $\ell=d+1$.

The aperture gives the argument of a boundary point at a chosen radius,
whereas inverse recovery uses a chosen support normal. Differentiating the
radial parametrization connects these two descriptions.

\begin{proposition}\label{prop:all-normal}
The upper boundary at this radius is $w(\rho)=\rho e^{i\Psi(\rho)}$.
Throughout this open regime $\Psi$ and $w$ are real analytic, including
a change between the two cases in Theorem~\ref{thm:aperture}. We have
\begin{equation}\label{eq:all-normal}
 \Psi'(\rho)=-\frac{\cot\omega_\ell}{\rho\eta},\qquad
 n=e^{i(\Psi+\phi_\ell)},\qquad
 h(\arg n)=\rho\cos\phi_\ell .
\end{equation}
Here $n$ is the outward unit normal. The two atoms and weights from
the aperture formula, restricted to the first $d$ coordinates,
give the unique observable law at $w$. Conjugation gives the lower arc.
\end{proposition}
\begin{proof}
Choose an index $j_*$ of a largest $b_j=\sqrt{1-r_j^2}$ at the profile
under consideration. Use $v=\omega_{j_*}$ as unknown and set, for $j\ne j_*$,
\[
 \omega_j=\arcsin\big((b_j/b_{j_*})\sin v\big),\qquad
 F(v)=v+\sum_{j\ne j_*}\omega_j-\pi .
\]
Every other angle is strictly acute. In fact two right angles would
already exhaust $\pi$ in a list of at least three positive angles.
Thus this chart is real analytic even when $v=\pi/2$, and also in
a neighborhood of tied largest sides with $v<\pi/2$. At the root
$F'(v)=1+\cot v\sum_{j\ne j_*}\tan\omega_j$. It is positive for
$v\le\pi/2$. For $v>\pi/2$, the sum of the other angles is
$\gamma=\pi-v<\pi/2$ and $\sum_{j\ne j_*}\tan\omega_j<\tan\gamma$,
which again gives $F'(v)>0$. The implicit function theorem and
$y=b_{j_*}/\sin v$ give analytic dependence. The arguments defining
the $\phi_j$ are taken on continuous local branches.

Differentiate $\cos\omega_j=r_j\cos\phi_j$ and use
$r_j\sin\phi_j=\eta\sin\omega_j$ to obtain
$d\omega_j=\eta\,d\phi_j-(\cot\omega_j/r_j)\,dr_j$.
Summing and using $\sum\omega_j=\pi$ gives the first identity in
\eqref{eq:all-normal}. Corollary~\ref{cor:all-membership} shows that
$w$ is on the boundary. Its tangent is
$e^{i\Psi}(1+i\rho\Psi')$, whose scalar product with the proposed
$n$ is $\cos\phi_\ell+\rho\Psi'\sin\phi_\ell=0$. An angular displacement
towards smaller arguments stays in the body and has initial direction
$-iw$, with $n\cdot(-iw)=-\rho\sin\phi_\ell<0$. This selects the
outward sign. Convexity gives global support at that normal. The
augmented law has constant product $e^{i\Psi}$, so its first $d$
variables have product mean $e^{i\Psi}\overline{\mathbb E Z_\ell}
=\rho e^{i\Psi}$. Apply Theorem~\ref{thm:source} for uniqueness.
\end{proof}

The normal formula makes the angular membership model usable for support-
function observations.

A smooth meeting of the nonunit boundary and the unit circle must be
distinguished from a higher-order contact. The aperture parameters give the
expansion at an ordinary junction and fix its curvature normalization.

\begin{corollary}[Curvature at an ordinary unit junction]\label{cor:ordinary-all}
Suppose the original profile is strictly balanced with angle sum below
$\pi$. Let $y_0,\eta_0$ be its aperture parameters and $\Psi_0$ its
upper unit endpoint. As the supporting angle $\psi$ approaches $\Psi_0$
from the nonunit side,
\[
 h(\psi)=1-\frac{\eta_0^2}{2}(\psi-\Psi_0)^2+
 O(|\psi-\Psi_0|^3).
\]
The limiting radius of curvature is $y_0^2$ on the nonunit side
and one on the circular side. In particular the boundary is $C^1$
and fails to be $C^2$ at each such junction.
\end{corollary}
\begin{proof}
Set $\rho=\cos e$, $e\downarrow0$. The chart in the preceding proof
extends analytically to $e=0$ by adjoining
$\omega_\ell=\arcsin(\sin e/y)$, which vanishes there. Its
$v$-derivative in $F$ vanishes there also. The original positive list
has at least three angles by strict balance and sum below $\pi$,
so the strict bound $F'(v)>0$ still holds, including for a right angle
in the original list. Hence $y=y_0+O(e)$, $\eta=\eta_0+O(e)$,
$\omega_\ell=e/y_0+O(e^2)$ and
$\phi_\ell=\eta_0 e/y_0+O(e^2)$. The first formula of
\eqref{eq:all-normal} gives
$d\Psi/de=\sin e\,\cot\omega_\ell/(\rho\eta)
=y_0/\eta_0+O(e)$.
It follows that $\psi=\Psi+\phi_\ell
=\Psi_0+e/(y_0\eta_0)+O(e^2)$ and
$h=\cos e\cos\phi_\ell=1-e^2/(2y_0^2)+O(e^3)$.
Analytic inversion proves the expansion, including the asserted
one-sided derivative. The radius $h+h''$ tends to
$1-\eta_0^2=y_0^2\in(0,1)$ there. Conjugation gives the other junction.
\end{proof}

This describes the ordinary junction before the later treatment of critical
contact.

For completeness every nonreal, nonunit upper boundary point occurs in this chart. Its radius is positive. In the strict partial-arc regime, continuity of the aperture at that radius makes every argument strictly between the endpoints a planar interior point. In the strict full-circle regime the same holds by the strict angle-sum test. At the interface where the augmented sum equals $\pi$, the nearby partial-arc solutions have $y\to1$, all $\omega_j\to\arccos r_j$ (including the appended mean), and $\Psi\to\pi$: at the interface all these angles are acute, so the first equation of Theorem~\ref{thm:aperture} applies in a neighborhood. Only the negative real point can therefore be a boundary point at that radius. The two other regimes at a positive radius allow at most the positive real point. Real extremal contacts are the endpoints of the real interval in Theorem~\ref{thm:regimes}. Strict convexity and the unique supporting normal make \eqref{eq:all-normal} one-to-one on the open upper nonunit arc. Thus the scalar parameter describes exactly the active contacts. At a unit point the radial normal applies.

\section{The four-mean normal atlas}
\label{sec:four}
Write the means as $(a,b,c,r_4)\in(0,1)^4$. Here $d=4$ and $R=R_3r_4$.
Set $s_x=\sqrt{1-x^2}$, $k=s_{r_4}$,
$R_3=abc$, $K=s_as_bs_c$, $Q=a^2+b^2+c^2$ and
$t(z)=\sqrt{1-|z|^2}$. For $u,v\in\mathbb C$ set
$u\cdot v=\operatorname{Re}(\bar u v)$. The function
\[
 F_3(z)=|z|^2-2R_3\operatorname{Re} z+Q-2-2Kt(z)
\]
gives $M_3(a,b,c)=\{z:|z|\le1,\ F_3(z)\le0\}$. Indeed an intermediate
pair moment $y$ must belong to the disks
$|y-ab|\le s_as_b$ and $|y-cz|\le s_c t(z)$.
The second condition is the reversed three-vertex Gram inequality.
The disks meet exactly when $|cz-ab|\le s_as_b+s_ct(z)$, whose square
gives $F_3(z)\le0$. This derivation also determines $y$ whenever the disks
touch externally.

The last disk step expresses support in a fixed direction as an optimization
over the three-mean body. Its explicit membership inequality allows the
active alternatives to be organized directly by the normal.

\begin{theorem}[Four-mean atlas]\label{thm:fouratlas}
For $n=e^{i\psi}$ let $w$ be the point where $n$ supports $M_4$ and
write $h=n\cdot w$. Set
\begin{equation}
 T=\frac{a^2+b^2+c^2+r_4^2-2-2s_as_bs_cs_{r_4}}{2abcr_4}.       \label{eq:fourthreshold}
\end{equation}
If $\cos\psi\ge T$, then $w=n$, $h=1$. Otherwise there is a unique
$\lambda>0$ with $F_3(z_\lambda)=0$. Its defining point is given by
$v=r_4 n+2\lambda R_3$, $z_\lambda=0$ when $v=0$, and
$z_\lambda=\rho v/|v|$ otherwise, where $0<\rho<1$ is the unique root of
\begin{equation}
 (k+2\lambda K)\frac{\rho}{\sqrt{1-\rho^2}}+2\lambda\rho=|v|.
                                                        \label{eq:fourradial}
\end{equation}
Then $w=r_4 z_\lambda+kt(z_\lambda)n$, and $|w|<1$.
Both $w$ and $h$ are real analytic on each open arc of these normals.
\end{theorem}

\begin{proof}
The support of a union of the last-step disks is the maximum of
$f_n(z)=r_4(n\cdot z)+kt(z)$ on $M_3$. Cauchy--Schwarz in
$\mathbb R^3$ gives a unique free maximum $1$ at $z_0=r_4 n$.
The identity $F_3(r_4 n)=2R_3r_4(T-\cos\psi)$ proves the first alternative.

Suppose $F_3(r_4 n)>0$. For $\lambda\ge0$, the function $f_n-\lambda F_3$ differs
from $v\cdot z+(k+2\lambda K)t(z)-\lambda|z|^2$ by a constant.
It is strictly concave, its maximizer lies inside the disk (the inward
increase of $t$ at the circle is of square-root order), and its radial
equation is \eqref{eq:fourradial}. For $v\ne0$ the left side increases from zero to
infinity. The vector equation for the maximizer has a nonsingular Jacobian
also at $v=0$. With $H=-\nabla^2 f_n+\lambda\nabla^2F_3>0$, it gives
\[
 \frac{d}{d\lambda}F_3(z_\lambda)
    =-\nabla F_3(z_\lambda)^{\mathsf T}H^{-1}\nabla F_3(z_\lambda).
\]
Here $F_3$ is strictly convex and is strictly negative somewhere: at $z=abc$
the disk centered at $ab$ contains its center and the other disk contains
that center strictly, since $ab(1-c^2)<s_c\sqrt{1-a^2b^2c^2}$ follows from $ab<1$. Thus the two disks overlap strictly.
Comparison with this strict feasible point shows $F_3(z_\lambda)<0$ for
large $\lambda$. Its derivative at a zero is strictly negative, since an
interior critical point of $F_3$ minimizes $F_3$. This proves existence and
uniqueness of the root and its analytic dependence on the normal.
For every feasible $z'$,
$f_n(z')\le(f_n-\lambda F_3)(z')\le(f_n-\lambda F_3)(z_\lambda)=f_n(z_\lambda)$.
In particular $h<1$. The active disk has positive radius and lies in the
unit disk. If $|w|=1$, its outer normal there would equal $w$, implying
$n=w$ and $h=1$.
\end{proof}

The atlas supplies a finite-dimensional calculation of the support and
contact laws.

There is an angle description of all four alternatives. Write
$\alpha_j=\arccos r_j$, $S=\sum\alpha_j$, $m=\max\alpha_j$.
If $S\ge\pi$ the body is the full disk. If $S<\pi$ and $2m<S$ its
unit part is the proper closed arc $|\psi|\le\arccos T$ on $[-\pi,\pi]$.
If $2m=S$ its only unit point is $1$, and if $2m>S$ its entire boundary
lies in the open disk. To verify the alternatives in terms of the means,
split the closed four-edge Gram path at its opposite vertex. The diagonal
must lie in two disks centered at $ab$ and $ncr_4$, with radii $s_as_b$
and $s_cs_{r_4}$. Conversely, given a common diagonal, the Gram triples glue
along their common pair of vectors. Physical realizability follows from
the cycle projection. Algebraically, intersection is equivalent to
\[
 |ab-ncr_4|\le s_as_b+s_cs_{r_4},
\]
which squares to \eqref{eq:fourthreshold}. At $n=-1$ this reduces to
$\cos(\alpha_1+\alpha_2)+\cos(\alpha_3+\alpha_4)\le0$, equivalent to
$S\ge\pi$. At $n=1$ it says that
$|\alpha_1-\alpha_2|\le\alpha_3+\alpha_4$ and
$|\alpha_3-\alpha_4|\le\alpha_1+\alpha_2$, equivalent to $2m\le S$.
Equality in the respective threshold tests gives $T=-1$ and $T=1$.

\subsection{Contact laws}
On the nonunit arc, and also at $F_3(r_4 n)=0$, the maximizing intermediate
moment $z_3$ belongs to the boundary of $M_3$ and $|z_3|<1$. It equals
$z_\lambda$ or $r_4 n$, respectively. External tangency of the disks gives
\[
 z_2=ab+s_as_b\frac{cz_3-ab}{|cz_3-ab|},\qquad z_4=w .
\]
The denominator is $s_as_b+s_c t(z_3)>0$. Moreover $|z_2|<1$:
otherwise the forward triangle inequality forces $z_3=cz_2$, while
external tangency places $z_2$ between $ab$ and $c^2z_2$, both interior
to the disk. Write $z_1=a$, $r_2=b$, $r_3=c$, and
\[
 \beta_j=\frac{z_j-r_jz_{j-1}}{1-|z_{j-1}|^2}\quad(2\le j\le4).
\]
Successive triangle equalities force the following almost sure identities:
\begin{equation}
 Z_j=r_j+\beta_j\left(\overline{Z_1\cdots Z_{j-1}}-\bar z_{j-1}\right),
 \qquad j=2,3,4.                                     \label{eq:foursource}
\end{equation}
Indeed they are the equality conditions in the covariance bound, and a
torus-valued law attaining these moments exists. Set $C=b-a\beta_2$,
$B=\bar C\beta_2$. Here $B\ne0$: tangency implies $\beta_2\ne0$,
while $C=0$ and $|Z_2|=1$ would imply $|\beta_2|=1$, then $a=b$ and
$z_2=1$. As $|C+\beta_2\bar Z_1|=1$, the first phase lies on the line
$\operatorname{Re}(B\bar Z_1)=\operatorname{Re}(B a)$.
Writing $v=iB/|B|$ and $L=(1-a^2+a^2(\operatorname{Re}v)^2)^{1/2}$,
the two values are $a+v(-a\operatorname{Re}v\pm L)$, with probability
$(1+a\operatorname{Re}v/L)/2$ on the plus sign. These probabilities are
forced by $\mathbb E Z_1=a$. Equation \eqref{eq:foursource} then gives
the unique joint phase law. For the original disk-valued model the
nonunit-boundary rigidity theorem applies. For $|w|=1$ the product has
constant modulus one and all variables are already on the torus.

Label the two atoms by the $+$ and $-$ ends of the chord, keeping
these labels even when the masses coincide. The unique maximizers
$z_3,w$ depend continuously on the normal by compactness, so the
formulas above give continuous masses and coordinates up to the
junctions. On the nonunit arcs a sign change of an imaginary part
requires a real coordinate on one atom. Its mean is real, so
both values must then be $+1,-1$: they are distinct in each coordinate
on a two-point torus law with $0<r_j<1$. To enumerate such laws only,
let $p$ be the larger mass. Then
the triangle inequality gives $2p-1\le r_j$ for every $j$, and being real
forces $2p-1=r_j$. Thus $2p-1=r_*:=\min_j r_j$. Each minimal coordinate
is $+1$ on the heavy atom and $-1$ on the light atom. Each other coordinate
has just two conjugate choices, by the intersection of the two circles
determined by its mean and the common masses. At most
$2^{4-\#\{j:r_j=r_*\}}\le8$ candidate laws result. For each, form its
moments $z_3,w$ and retain those with $|z_3|,|w|<1$, $F_3(z_3)=0$,
$|n|=1$ for $n=(w-r_4 z_3)/(kt(z_3))$, and
$r_4 n-kz_3/t(z_3)=\lambda\nabla F_3(z_3)$ for some $\lambda>0$.
These tests are sufficient by strict concavity, and necessary by
Theorem~\ref{thm:fouratlas}. The surviving normals thus locate exactly
the zeros on the nonunit arcs. Cutting at them and at the junctions
gives nonunit intervals on which each sign is constant for each
chord label. At each interior zero, compare the signs on the two
adjacent intervals for the same chord label.

At a unit point the entire family of laws is particularly simple.
Choose any torus-valued $(Z_1,Z_2,Z_3)$ with the specified means and
$\mathbb E(Z_1Z_2Z_3)=r_4 n$ and set $Z_4=n\overline{Z_1Z_2Z_3}$.
Equality in the mean-modulus bound proves the converse. At $F_3(r_4 n)=0$
the preceding chord construction applies. When $F_3(r_4n)<0$ the point
$r_4n$ is interior to $M_3$ by the strict inequalities in the three-mean
test. Corollary~\ref{cor:unit-sources} then gives affine families of
every finite dimension.
For example $(a,b,c,r_4)=(3/5,4/5,5/13,12/13)$ has $S=\pi$, so $T=-1$:
the full disk has a unique two-point law over $-1$ and affine
families of every finite dimension over each other unit point.

\subsection{Transition coefficients}
For a threshold normal $n_*=e^{i\psi_*}$, set
\[
 G(n)=2[(1+K/k)r_4 n-R_3],\qquad
 D(n)=|G(n)|^2-r_4^2(G(n)\cdot n)^2 .
\]
This is positive at $n_*$ because $G(n_*)=\nabla F_3(r_4 n_*)\ne0$ and $r_4<1$.
As $F_3(r_4 n)\downarrow0$ from the nonunit side,
\begin{equation}
 1-h(\psi)=\frac{F_3(r_4 n)^2}{2D(n)}+O(F_3(r_4 n)^3).
                                                         \label{eq:fourdeficit}
\end{equation}
At the free maximizer the negative Hessian of $f_n$ is
$H_0=I+r_4^2nn^{\mathsf T}/k^2$, in real planar coordinates. Its inverse
is $I-r_4^2nn^{\mathsf T}$. The analytic stationarity equation yields
$z_\lambda=r_4 n-\lambda H_0^{-1}G+O(\lambda^2)$ and
$F_3(z_\lambda)=F_3(r_4 n)-\lambda D+O(\lambda^2)$. Substituting the zero into
the quadratic Taylor expansion of $f_n$ proves \eqref{eq:fourdeficit},
with a real analytic remainder up to the junction.

At an ordinary endpoint $-1<T<1$, the limiting radius of curvature
on the nonunit side is
\[
 (h+h'')_{\mathrm{nonunit}}=1-\frac{(2R_3r_4\sin\psi_*)^2}{D(n_*)}
 =\frac{k^2|G(n_*)|^2}{D(n_*)}\in(0,1),
\]
since $G\cdot(in)=2R_3\sin\psi$. The unit side has radius one, so the joined
curve is $C^1$ and fails to be $C^2$. At $T=1$, $F_3(r_4 n)=2R_3r_4(1-\cos\psi)$.
Analytic continuation of the constrained multiplier through zero, together
with conjugation symmetry, gives
\[
 1-h(\psi)=\frac{R_3^2r_4^2}{2D(1)}\psi^4+O(\psi^6).
\]
The point $w=e^{i\psi}(h+ih')$ has argument $\psi+O(\psi^3)$, and
$|w|^2=h^2+(h')^2$. Thus the same leading coefficient describes its
radial gap as a function of the polar angle. Write $D_i(n)$ for the
denominator $D(n)$ with $r_i$ appended last and put
$F=2R(T-\cos\psi)$, independent of this choice. Expanding the squares
and using $s_x^2=1-x^2$ gives
\[
 D_i(n)-D_j(n)=4(r_j^2-r_i^2)F .
\]
Thus the transition coefficients agree at the junction. Near it,
both denominators stay positive, so
\[
 \frac{F^2}{2D_i}-\frac{F^2}{2D_j}
 =\frac{2(r_i^2-r_j^2)F^3}{D_i D_j}=O(F^3).
\]

\subsection{One extra observation on a four-cycle}
Suppose all four means are $r\in(0,1/\sqrt2)$ and the product equals $-1$.
What changes if the chord $w=\mathbb E(Z_1Z_2)$ is observed too?
For $m_0=\sqrt2\,r$, the two exact bounds are
\[
 \max_{\rm laws}|\Im w|=1-\frac{m_0^2}{2-m_0},
 \qquad
 \max_{\rm Gram}|\Im w|=\sqrt{1-m_0^2}.
\]
Indeed, the Gram triangles on the two sides of the chord require
$|w\pm r^2|\le1-r^2$, and gluing along the chord suffices. For actual
laws the phases have unit modulus. Choose pointwise $u^2=Z_1Z_2$
and put $v=i\bar u$, so $v^2=Z_3Z_4$. Each pair midpoint lies on
the segment between its two square roots, since $Z_1/u,Z_2/u$ are
conjugates and likewise for the other pair. Thus
$((Z_1+Z_2)/2,(Z_3+Z_4)/2,Z_1Z_2)$ is a convex combination of
$(\pm u,\pm v,u^2)$ with independent signs. Taking expectations puts
$(r,r,w)$ in the compact convex hull of all $(U,V,U^2)$ with
$|U|=|V|=1$ and $(UV)^2=-1$. Conversely any such mixture gives a
law of $(U,U,V,V)$. Writing $UV=i\sigma$, $\sigma=\pm1$, the
conditions on the means are equivalent to
$\mathbb E[U{\bf1}_{\{\sigma=\pm1\}}]=r(1\pm i)/2$.

For a unit phase of mean $a$, the second moment runs through the disk of
centre $a^2$ and radius $1-|a|^2$. The bound follows by centering,
and chords through $a$ realize every boundary point by doubling the
chord direction angle. Mixtures give the interior. With
$s=2\Pr(\sigma=1)-1$, combining the two conditional disks gives
\[
 |s|\le1-m_0,\qquad
 \left|w+\frac{i m_0^2s}{1-s^2}\right|
 \le 1-\frac{m_0^2}{1-s^2}.
\]
Conversely choose the conditional laws and put $V=i\sigma\bar U$.
The top ordinate is $1-m_0^2/(1-s)$, maximal at $s=m_0-1$. Conjugation
gives the lower bound. The difference of the squared Gram and phase
bounds is $2m_0^3(1-m_0)/(2-m_0)^2>0$. As $e=4\arccos r-\pi\downarrow0$
the phase bound is $3e/4+O(e^2)$ and the Gram bound is asymptotic to
$\sqrt{e/2}$. These formulas concern a projection with one chord.
For the full four-label body see \cite{SSA} and the preprint
\cite[Theorems 1--3]{McBee}. The calculation above is independent of
the latter's proposed characterization.

Three atoms are necessary and sufficient for the top ordinate.
Indeed the plus component is deterministic there and the minus
component uses one chord. Conversely, in any two-atom law all four
phases have the same probabilities and the same real mean $r>0$.
The two unit endpoints of a chord with these barycentric data are
unique up to conjugation, by the cosine rule. Each coordinate is
therefore either a fixed phase variable $U$ or $\bar U$. Their
product is $U^j$ with $j\in\{0,\pm2,\pm4\}$. The case $j=0$ is
impossible, $|j|=2$ forces a zero real mean, and $|j|=4$ restricts
$U$ to the fourth roots of $-1$. A mixture of two such roots
with real mean has mean $0$ or $\pm1/\sqrt2$. All cases are excluded
by the strict range of $r$.

\paragraph{Which graphs retain exactness?}
For a finite simple graph, compare complex correlation matrices
restricted to its edges with convex mixtures of the corresponding
phase entries $q_j\bar q_k$. The two sets coincide exactly when
each edge belongs to at most one simple cycle, i.e., each component is a cactus. Indeed, on such a
graph decompose each cycle by Theorem~\ref{thm:cycle} and represent
each remaining edge separately by a random unit phase of the given
mean. Sample these blocks independently. All cycle products equal
one pointwise, so integration along paths from one root per connected
component gives vertex phases with the required edge entries.

For the converse, exactness passes to subgraphs by projection
and to edge contractions by duplicating a vertex in the Gram
representation. A contracted edge has mean one, forcing its endpoint
phases to agree almost surely. Two distinct cycles sharing an edge
give three internally disjoint paths with common endpoints. To see
this, take a segment of the second cycle containing an edge outside
the first, with ends on the first and no internal vertex there.
This segment and the two arcs of the first cycle are the three paths.
At most one has length one since the graph is simple. Keep only
these paths, put the single edge first if present, and contract
them to lengths $1,2,2$ to obtain the four-vertex graph missing one edge.
Label its cycle $0,1,2,3,0$ and its chord $\{0,2\}$. To apply the
preceding calculation, put $Z_j=q_{j-1}\bar q_j$ for $1\le j\le3$
and $Z_4=-q_3\bar q_0$. Then $\prod_j Z_j=-1$ and the cyclic edge means
are $r,r,r,-r$ when all four $Z_j$ have mean $r$. Conversely, starting
with $q_0=1$, the first three relations recover the vertex phases and
the product constraint gives the fourth relation. The chord entry is
$w=\mathbb E(q_0\bar q_2)$, with Gram counterpart $X_{02}$.
The two bounds just proved differ strictly on that graph.

There is also a linear separating inequality with a sharp constant.
For unit complex numbers $u,v,x,y$ one has
\[
 \left|x-\frac{u+v}{\sqrt2}\right|^2+
 \left|y-\frac{u+iv}{\sqrt2}\right|^2\ \ge\ 3-2\sqrt2 .
\]
The left side uses only the five edge entries after expansion.
Minimizing over $x,y$ gives the sum of $(\sqrt{1+t}-1)^2$
for $t=\Re(u\bar v),\Im(u\bar v)$. Each term is at least
$t^2/(1+\sqrt2)^2$. Equality is possible with $u=v$.
For unit vectors one can take $u,v$ orthogonal and both residuals
zero. This also proves strict separation independently of the slice
calculation.

\section{Inverse recovery from one boundary contact}\label{sec:inverse}
Let $d\ge2$ be known, $r_j=\cos\alpha_j$, $0<\alpha_j<\pi/2$,
and $S=\sum_j\alpha_j$.
Write $h(\psi)=\max_{w\in M_d(r)}\operatorname{Re}(e^{-i\psi}w)$.
Two real normals give the following inverse problems. At the negative
normal take
\begin{equation}\label{eq:negativechamber}
 S<\pi,\qquad \psi_0=\pi,\qquad \varepsilon=-1,\qquad q_j=\alpha_j.
\end{equation}
At the positive normal assume, after permutation, that
\begin{equation}\label{eq:dominance}
 \alpha_1>\sum_{j=2}^d\alpha_j,\qquad \psi_0=0,\qquad
 \varepsilon=1,\qquad q_1=\alpha_1,\quad q_j=-\alpha_j\ (j>1).
\end{equation}
In either case put $x_j=\tan q_j$, $\vartheta=\sum_j q_j$,
$A=\sum_jx_j$, $B=\sum_jx_j^3$, $c=\cos\vartheta$ and $s=\sin\vartheta$.
We have $0<\vartheta<\pi$, $s>0$ and $A>0$.

The forward model has a finite unordered profile, but its support function
contains infinitely many derivatives. The active curve converts these local
observations to power sums through a rational function; the remaining issue
is injectivity and the least number of derivatives.

\begin{theorem}\label{thm:inverse}
In each of the regimes \eqref{eq:negativechamber} and \eqref{eq:dominance},
$h$ is real analytic near the indicated normal $\psi_0$.
The list $h(\psi_0),h''(\psi_0),\ldots,h^{(2d-2)}(\psi_0)$ determines
the multiset of means. In each regime this order is optimal: even on
profiles with distinct coordinates, distinct arbitrarily close profiles
can have identical derivatives through order $2d-3$, including the
function value. The upper bound also holds in the presence of ties.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:inverse}]
We first determine the boundary near the real contact, then recover the means.
\subsection{The active curve}
The distance $\arccos\operatorname{Re}\langle u,v\rangle$ on the
unit sphere of a complex Hilbert space is the spherical metric for its
underlying real inner product. For circle-valued coordinates let
$U_0=1$, $U_j=Z_1\cdots Z_j$ in $L^2$. The distances of successive
$U_j$ are $\alpha_j$. In \eqref{eq:negativechamber} the triangle
inequality gives $\operatorname{dist}(U_0,U_d)\le S=\vartheta$,
so $\operatorname{Re}\mathbb E U_d\ge c$. In \eqref{eq:dominance}
it gives $\operatorname{dist}(U_0,U_d)\ge\alpha_1-\sum_{j>1}\alpha_j
=\vartheta$, so $\operatorname{Re}\mathbb E U_d\le c$. The phase
replacement for disk-valued coordinates preserves the product moment.
Equal masses on $(e^{iq_j})_{j=1}^d$ and its conjugate attain the bound
in each case. The resulting moment $c$ has modulus below one. By strict
convexity and uniqueness of the nonunit boundary law, $c$ is the only
contact in this direction and this is its only law.

For directions tending to $\psi_0$ all contacts converge to $c$ by
compactness. Nearby contacts have modulus below one, and each has
a two-point law on $\mathbb T^d$. After ordering the atoms, their weights
tend to $1/2$ and their coordinates to $(e^{iq_j})$ and $(e^{-iq_j})$,
respectively. To see this, extract convergent subsequences of the two
atoms and the weights. The limit realizes $c$. Its unique law fixes
both atoms and weights up to simultaneous interchange. Ordering the
atoms by proximity of the first coordinate to $e^{i\alpha_1}$ resolves
this interchange for all sufficiently small directions.

Write the weights as $(1+\eta)/2,(1-\eta)/2$ and each pair of phases
as $e^{i(\gamma_j+\omega_j)}$, $e^{i(\gamma_j-\omega_j)}$, choosing
real representatives near $\gamma_j=0$, $\omega_j=q_j$.
The constraint $e^{i\gamma_j}(\cos\omega_j+i\eta\sin\omega_j)=r_j$
has the unique local solution
\[
 \sin\omega_j=\frac{\sin q_j}{\sqrt{1-\eta^2}},
 \qquad \gamma_j=-\arcsin(t x_j),\qquad
 t=\frac{\eta}{\sqrt{1-\eta^2}}.
\]
Thus every sufficiently near contact belongs to the same analytic curve.
Conversely, each small real $\eta$ gives an actual feasible law. Put
$\Omega=\sum_j\omega_j$ and $\Gamma=\sum_j\gamma_j$. Its product moment is
\[
 W=e^{i\Gamma}(\cos \Omega+i\eta\sin \Omega).
\]
Differentiating with respect to $\eta$ yields
$\gamma'_j=-\tan\omega_j/(1-\eta^2)$ and
$\omega'_j=-\eta\gamma'_j$. Consequently
\[
 W'=i e^{i\Gamma}\left(\sin \Omega-\cos \Omega\sum_j\tan\omega_j\right).
\]
At $\eta=0$ the bracket equals $s-cA$. It is positive in
\eqref{eq:negativechamber}: for $\vartheta<\pi/2$ the tangent addition
formula gives $\tan\vartheta>\sum_j\tan\alpha_j$, and for
$\vartheta\ge\pi/2$ we have $c\le0$. It is negative in \eqref{eq:dominance}:
writing $T=\sum_{j>1}\alpha_j$ gives $\tan T\ge\sum_{j>1}\tan\alpha_j$
and $\tan(\vartheta+T)>\tan\vartheta+\tan T$, hence $A>\tan\vartheta$.
In particular the tangent never vanishes near $\eta=0$, and
$\Gamma'(0)=-A\ne0$. At a contact the feasible curve is tangent to
the supporting line. Continuity selects its outward normal
$e^{i(\psi_0+\Gamma)}$. Since $\Gamma$ is locally invertible and every
nearby normal has a contact, this proves activity on the local branch.
Writing $u=\psi-\psi_0$ gives
\begin{equation}\label{eq:normal-inverse}
 u(t)=-\sum_j\arcsin(t x_j),\quad
 h(\psi_0+u)=\varepsilon\cos \Omega,\quad
 \frac{d\Omega}{du}=-\eta,\quad h'(\psi_0+u)=\varepsilon\eta\sin \Omega .
\end{equation}
Analyticity follows from the inverse function theorem. Conjugation
makes $h(\psi_0+u)$ even in $u$. Expanding gives
\begin{equation}\label{eq:quartic-inverse}
 h(\psi_0+u)=\varepsilon\left[c-\frac{s}{2A}u^2+
 \left(\frac{s(B+3A)}{24A^4}-\frac{c}{8A^2}\right)u^4\right]
 +O(u^6).
\end{equation}
Indeed $u=-At-Bt^3/6+O(t^5)$ and $\eta=t-t^3/2+O(t^5)$.
Integrating $d\Omega/du=-\eta$ with $\Omega(0)=\vartheta$ gives the expansion.
For $d=2$, $s/A=r_1r_2$ in both regimes, in agreement with the
exact disk $M_2(r)$.

\subsection{Finite reconstruction and sharpness}
Since $\sin \Omega>0$ near $u=0$, \eqref{eq:normal-inverse} expresses the
parameter in terms of the measured support, evaluated at $\psi_0+u$:
\begin{equation}\label{eq:t-observed}
 t(u)=\frac{\varepsilon h'(\psi_0+u)}
 {\sqrt{1-h(\psi_0+u)^2-h'(\psi_0+u)^2}}.
\end{equation}
Its derivative at zero is $-1/A$. Knowing $h$ through order $2d-2$
gives $t$ through order $2d-3$, hence by formal inversion $u(t)$
through the same order. For $p_m=\sum_j x_j^m$, the coefficient of
$t^{2k+1}$ in $-u(t)$ is
\[
 \frac{\binom{2k}{k}}{4^k(2k+1)}p_{2k+1}.
\]
We thus know the $d-1$ numbers $p_1,p_3,\ldots,p_{2d-3}$.

Introduce the polynomial and its quotient
\[
 N(z)=\prod_j(1+x_jz),\qquad H(z)=N(z)/N(-z).
\]
The series of $\log H$ at zero is
\[
  2\sum_{k\ge0}\frac{p_{2k+1}}{2k+1}z^{2k+1}.
\]
The known data fix
$H$ through degree $2d-2$, since the logarithm is odd. They also fix
$H(i)=e^{2i\vartheta}$ because $\vartheta=\arccos(\varepsilon h(\psi_0))$.
If $N_1,N_2$ correspond to the same data, then the polynomial
\[
 D(z)=N_1(z)N_2(-z)-N_2(z)N_1(-z)
\]
is odd, has degree at most $2d-1$, and vanishes to order at least
$2d-1$ at zero. Thus $D(z)=b z^{2d-1}$, and $D(i)=0$ forces $b=0$.
All $x_j$ are positive in \eqref{eq:negativechamber}, while $x_1>|x_j|$ for $j>1$ in \eqref{eq:dominance}. In both cases $N(z)$ and $N(-z)$
are relatively prime. Their degrees and $N(0)=1$ fix $N$ uniquely.
Its zeros, with multiplicities, give $x_j$ and
$r_j=(1+x_j^2)^{-1/2}$.

This argument gives a reconstruction by real linear equations followed
by one polynomial factorization. Form the known Taylor polynomial $H_*$
of $H$ through degree $2d-2$. For the $d$ unknown real coefficients of
$N$, with constant coefficient one, impose
\[
 N(z)-H_*(z)N(-z)=O(z^{2d-1}),\qquad
 \operatorname{Im}\{e^{-i\vartheta}N(i)\}=0.
\]
The physical $N$ satisfies these equations. For any other candidate of
degree at most $d$, the same cross-multiplication gives $D=0$, including
when the candidate vanishes at $i$. Coprimality of the physical pair and
normalization give uniqueness.

For sharpness work in a chamber where all $x_j^2$ are distinct, and fix
an ordering of the angles. The absolute Jacobian of
$(x_1,\ldots,x_d)\mapsto(\vartheta,p_1,p_3,\ldots,p_{2d-3})$ is
\begin{equation}\label{eq:inverse-jac}
 \left(\prod_{k=1}^{d-1}(2k-1)\right)
 \frac{\prod_{i<j}|x_j^2-x_i^2|}{\prod_j(1+x_j^2)}.
\end{equation}
Indeed, put $y_j=x_j^2$. The derivative of $\vartheta=\sum_j\arctan x_j$
is $1/(1+y_j)$ in column $j$. After multiplying each column by $1+y_j$
and removing the odd integer row factors, the rows evaluate the monic
polynomials $1,1+y,y(1+y),\ldots,y^{d-2}(1+y)$. Their determinant
is Vandermonde. We may therefore hold $\vartheta$ and the moments of
orders strictly below $2d-3$ fixed while varying $p_{2d-3}$ in an open
interval. The profiles remain distinct up to permutation. By
\eqref{eq:normal-inverse}, series reversion, integration of
$d\Omega/du=-t/\sqrt{1+t^2}$, and evenness about $\psi_0$, these lower data alone
fix all derivatives through order $2d-3$. When $d=2$ this means
$h(\psi_0)=\varepsilon\cos\vartheta$ and $h'(\psi_0)=0$. This proves the lower bound and
completes Theorem~\ref{thm:inverse}.
\end{proof}

The reconstruction is local in the observed direction and exact in the data,
with a separate argument for the necessary order.

It concerns exact derivatives
at a known normal. Stability under noisy observations of the function
is a separate inverse problem.

\subsection{Four scalar invariants in dimension five}
Consider the scalar data $R=\prod r_j$, $S=\sum\alpha_j$,
$m=\max\alpha_j$ and $A$ from the positive-normal convention \eqref{eq:dominance}. They determine a dominant profile for $d=4$:
for the three positive minor tangents $u_j$, their sum is $\tan m-A$
and
\[
 \prod_j(1+i u_j)=\frac{\cos m}{R}\,e^{i(S-m)}
\]
determines the other two elementary symmetric functions. For $d=5$
these four data together with $B$ still suffice. If $e_l$ are the
elementary symmetric functions of the four minor tangents, one knows
$e_1=\tan m-A$, $e_2-e_4$ and $e_3$ by the same product identity.
Now $\tan^3 m-B=e_1^3-3e_1 e_2+3e_3$ and $e_1>0$ give $e_2$ and
then $e_4$.

The fourth-order measurement in \eqref{eq:quartic-inverse} can be
necessary in dimension five even if the four scalar data are given.
Take $\tan m=1$ and let the four minor tangents be the roots divided
by $20$ of either polynomial
\[
 P_0(y)=(y-1)(y-2)(y-3)(y-4),\qquad
 P_1(y)=P_0(y)+(y^2+400)/1000.
\]
At the successive half-integers from $1/2$ to $9/2$ both have signs
$+,-,+,-,+$ (the negative values of $P_0$ have magnitude $15/16$).
Each has four positive simple roots. Their sums equal ten, hence the
sum of the smaller angles is less than $1/2<\pi/4=m$.
Since $P_0(20i)=P_1(20i)$, the complex products $\prod(1+i u_j)$
agree. Their arguments fix the sum of the minor angles on the interval
just established. Thus $R,S,m,A$ coincide. After rescaling
the roots, $e_2$ increases by $1/400000$, while $e_1=1/2$ and $e_3$
stay fixed. It follows that $B$ increases by $3/800000$ and the
fourth derivatives differ. Adding the same sufficiently small positive
angles to both profiles preserves this counterexample in every $d>5$.

\section{Quartic contact at the critical polygon inequality}
\label{sec:critical}
At equality in the polygon inequality the quadratic description of the
positive contact degenerates. The first nonzero coefficient must be computed
from the next angular terms; the difference of tangent sums is its natural
parameter.

\begin{corollary}\label{cor:critical}
Suppose $d\ge3$, $0<\alpha_j<\pi/2$ and, after permuting the means,
$m=\alpha_1=\sum_{j=2}^d\alpha_j$. Let
\[
 A=\tan m-\sum_{j=2}^d\tan\alpha_j>0 .
\]
The body meets the unit circle only at $1$, where the law of the phases
is unique. Its support function is real analytic near the positive normal and
\[
 1-h(\phi)=\frac{\phi^4}{8A^2}+O(\phi^6).
\]
The boundary radius in polar angle has the same quartic coefficient.
\end{corollary}

\begin{proof}
Append the largest angle last. The other $d-1$ angles have total
$m<\pi/2$, so the negative-normal argument of Section~\ref{sec:inverse}
gives $\operatorname{Re}z\ge\cos m$ for their product moment $z$, with
equality at $z=\cos m$. If the full product moment has modulus one
and value $n$, then all phases lie on the circle, their product is $n$
almost surely, and $z=n\cos m$. Hence $n=1$. At $z=\cos m$ the preceding
body has a nonunit boundary point in dimension $d-1\ge2$. Its unique
law has equal masses on the two conjugate tuples with angles
$\alpha_2,\ldots,\alpha_d$. The last phase is then fixed by the
almost sure product. Thus with the original indexing the two tuples can
be written with angles $q=(m,-\alpha_2,\ldots,-\alpha_d)$ and $-q$.
They also verify attainment of $1$.

The tangent addition formula gives $A>0$, since the sum defining $m$
has at least two positive summands. Supports at neighboring nonzero
normals are nonunit: the $C^1$ boundary at $1$ has the radial normal
there, and $1$ is the only unit point. Their unique two-point laws
converge, up to exchange, to the two tuples just found. As in
Section~\ref{sec:inverse}, this places all contacts on the feasible
analytic curve $W(\eta)=e^{i\Gamma}(\cos \Omega+i\eta\sin \Omega)$ associated with
$q$. Here $\Omega(0)=0$, $W'(0)=-iA$ and $\Gamma'(0)=-A$.
The regular tangent and local invertibility of $\Gamma$ imply
$\phi=\Gamma$, $h=\cos \Omega$ and $d\Omega/d\phi=-\eta$ on both sides of zero.
These identities follow from differentiation of the curve and do not
require division by $\sin \Omega$. Since $\Gamma=-A\eta+O(\eta^3)$,
integration gives $\Omega(\phi)=\phi^2/(2A)+O(\phi^4)$.
The coefficient $1/(8A^2)$ is therefore the square of the quadratic coefficient $1/(2A)$, times the factor $1/2$ from the cosine expansion. This proves the support expansion. Finally
$w=e^{i\phi}(h+ih')$ gives $|w|^2=h^2+(h')^2$ and
$\arg w=\phi+O(\phi^3)$, which yield the same coefficient in polar angle.
\end{proof}

The quartic contact changes the scales of the inverse problem.

The dimension restriction is sharp. For $d=2$ criticality means
$r_1=r_2=r$, and the disk centered at $r^2$ of radius $1-r^2$ has
$1-h(\phi)=r^2(1-\cos\phi)=r^2\phi^2/2+O(\phi^4)$.

At a quartic contact the usual quadratic inverse parametrization loses its
leading term. The active relation still encodes the profile, but its
reparametrization shifts the orders of the useful derivatives.

\begin{corollary}[Inversion at the quartic contact]\label{cor:criticalinverse}
Within the critical class of Corollary~\ref{cor:critical} of known
size $d\ge3$, the derivatives of $h$ at zero through order $2d$
determine the multiset of means, including multiplicities.
The order $2d$ is minimal, even locally on a nonempty open set in the
critical class with distinct means.
\end{corollary}

\begin{proof}
In the preceding proof $\Omega(\phi)=\phi^2/(2A)+O(\phi^4)$ is even and
positive on both punctured sides of zero. Thus it is the unique local
nonnegative branch of $\arccos h(\phi)$. Its Taylor polynomial through
degree $2d-2$ is determined by $h$ through degree $2d$: indeed,
\[
 \Omega(\phi)=2\arcsin\left(
   \phi^2\sqrt{\frac{1-h(\phi)}{2\phi^4}}\right),
\]
where the square root is real analytic and positive near zero after
removing the singularity. Hence $\eta=-d\Omega/d\phi$ and
$t=\eta/\sqrt{1-\eta^2}$ are known through degree $2d-3$.
Since $t'(0)=-1/A$, series inversion in
$\phi(t)=-\sum_j\arcsin(t x_j)$, $x_j=\tan q_j$, determines
$p_1,p_3,\ldots,p_{2d-3}$. With $N(z)=\prod_j(1+x_jz)$, the last
datum for $H(z)=N(z)/N(-z)$ is $H(i)=1$ because $\vartheta=\sum q_j=0$.
The odd-polynomial comparison in Section~\ref{sec:inverse} now applies
verbatim. There is no cancellation: $x_1=\tan m$ strictly exceeds
every $|x_j|$ for $j>1$. The poles of $H$ give all $x_j$.

For the lower bound, choose distinct smaller positive angles with sum
$m<\pi/2$. Then the squared moduli $x_j^2$ are pairwise distinct.
The nonzero Jacobian in \eqref{eq:inverse-jac} gives local coordinates
$(\vartheta,p_1,p_3,\ldots,p_{2d-3})$ even at $\vartheta=0$: its derivation
only differentiates $\sum_j\arctan x_j$ and the odd power sums on an
open set of signed $x_j$. In these coordinates fix $\vartheta=0$ and
$p_1,\ldots,p_{2d-5}$, using odd indices, and vary $p_{2d-3}$.
The resulting curve consists of critical profiles. Shrinking it keeps
the signs, the ordering and $m<\pi/2$. The functions $\phi(t)$ and their
inverses agree through degree $2d-5$, so $\Omega$ agrees through degree
$2d-4$ by $\Omega'=-\eta$ and $\Omega(0)=0$. Evenness gives
$\Omega_1-\Omega_2=O(\phi^{2d-2})$. Since both $\Omega_j$ are $O(\phi^2)$,
$\cos \Omega_1-\cos \Omega_2=O(\phi^{2d})$. The two support jets thus agree
through degree $2d-1$ while the ordered profiles differ. In particular
for $d=3$ only $p_1=A$ is fixed on the critical curve. The quartic term
is fixed, $p_3$ varies, and the sixth-order jet distinguishes the
profiles by the upper bound.
\end{proof}

Identification therefore survives in the critical class with the stated
derivative data.

\section{Two worked examples and the scope of identification}
\paragraph{Recovering three means from the left.}
Consider data with $h(\pi)=-3/\sqrt{34}$ and the local expansion
\[
 h(\pi+u)=-\frac{3}{\sqrt{34}}+
 \frac{\sin S}{2A}u^2+
 \left\{\frac{\cos S}{8A^2}-\frac{\sin S(B+3A)}{24A^4}\right\}u^4+O(u^6),
 \quad A=\frac{13}{12},\quad B=\frac{307}{1728}.
\]
By \eqref{eq:quartic-inverse}, the constant determines $S$ and the next
two coefficients determine $A,B$ sequentially. Here $\tan S=5/3$.
Writing $e_j$ for the elementary symmetric functions of the three positive
tangents $x_j$, one has $e_1=A$,
$(1-e_2)\tan S=A-e_3$ and $B=A^3-3Ae_2+3e_3$.
Solving gives $e_2=3/8$, $e_3=1/24$. Thus the reconstructed polynomial is
\[
 X^3-\frac{13}{12}X^2+\frac{3}{8}X-\frac1{24}
 =(X-\tfrac14)(X-\tfrac13)(X-\tfrac12).
\]
The three means are $4/\sqrt{17},3/\sqrt{10},2/\sqrt5$.
Their largest angle is smaller than the sum of the others:
the tangent of that sum is $7/11>1/2$. The left contact resolves a profile
for which the positive contact lies on a whole unit arc.

\paragraph{Five distinct means and an ordinary junction.}
Choose $\omega_j=j\pi/15$ for $1\le j\le5$, with sum $\pi$, and let
\[
 r_j=\sqrt{1-\tfrac{16}{25}\sin^2(j\pi/15)}.
\]
The angles $\alpha_j=\arcsin(\tfrac45\sin\omega_j)$ sum to less than $\pi$.
They satisfy strict balance: the function $x\mapsto\arcsin(\tfrac45\sin x)$
is increasing and strictly concave on $(0,\pi/2)$ and vanishes at zero,
so the third and fourth angles alone sum to more than the fifth.
The aperture construction gives $y=4/5$, $\eta=3/5$ and
\[
 \Psi=\pi-\sum_{j=1}^5
              \arctan\left(\tfrac35\tan\frac{j\pi}{15}\right).
\]
At this endpoint the masses are $4/5$ and $1/5$. The two limiting radii
of curvature are $16/25$ and $1$. In particular
$1-h(\Psi+u)=9u^2/50+O(u^3)$ for $u\downarrow0$.

\paragraph{Identical bodies.}
For known $d$ and $0<r_j<1$, two profiles give the same body precisely
when they are permutations of each other or both angle sums are at
least $\pi$. Theorem~\ref{thm:regimes} and Theorem~\ref{thm:inverse}
prove both implications. For example, both three-dimensional profiles
$(\cos(\pi/3),\cos(\pi/3),\cos(\pi/3))$ and
$(\cos(2\pi/5),\cos(2\pi/5),\cos(2\pi/5))$ give the full disk.
For $0<r_j<1$ and $S<\pi$, the exact analytic germ at the left contact
also determines an unknown finite $d$. All Taylor coefficients determine the
rational function $H$ in Section~\ref{sec:inverse}, whose reduced
denominator has degree $d$. This assertion supplies no fixed derivative
order uniform over unbounded $d$. A mean equal to one can be deleted
without changing the body.

For a zero first mean, take $d=3$ and
$(\alpha_2,\alpha_3)=(\pi/8,\pi/8)$ or $(\pi/12,\pi/6)$.
Both profiles have $S=3\pi/4$. With $a=0$, $b=\cos\alpha_2$ and
$c=\cos\alpha_3$, the left side of the second inequality in
\eqref{eq:three-body} factors as
$(\cos(\alpha_2+\alpha_3)-t(z))(\cos(\alpha_2-\alpha_3)+t(z))$.
The second factor is positive in both cases. Thus
Proposition~\ref{prop:three} gives the same disk $|z|\le1/\sqrt2$
for the two distinct profiles.

Observations of a translated
factorization-defect body use a different origin. Adding back the known
product of the means restores the normalization used here.

For fixed $d\ge3$ and $0<r_j<1$, only the full disk fails to identify the
unordered profile. For $d=2$ the centre $R$ and radius $L$ of $M_2$ give
$r_1^2+r_2^2=1+R^2-L^2$ and $r_1^2r_2^2=R^2$, even at the boundary.

\begin{corollary}[Exact distance to the unit disk]\label{cor:distance}
With Euclidean Hausdorff distance $d_H$ between compact sets,
\[
 d_H(M_d(r),\overline{\mathbb D})=1+\cos\bigl(\min\{S,\pi\}\bigr).
\]
Uniform recovery over the whole class $S<\pi$ fails even at $d=3$ with
distinct means.
\end{corollary}
\begin{proof}
For a nonempty centered section at radius $\rho>0$ and half-angle
$\beta$, its support in direction $0\le\psi\le\pi$ is
$\rho\cos((\psi-\beta)_+)$, with $v_+=\max(v,0)$.
This function is nonincreasing in $\psi$, also for a full circle.
Taking the supremum over radii (including the origin if present)
preserves monotonicity. The minimum support is therefore $h(\pi)$.
For compact convex sets the Hausdorff distance is the uniform difference
of their support functions: each inclusion $K\subseteq K'+e\overline{\mathbb D}$
is equivalent by supporting half-planes to $h_K\le h_{K'}+e$.
Here $M_d\subseteq\overline{\mathbb D}$, so its distance to the disk is
$1-h(\pi)$, and the real endpoint formula gives the assertion.

Take two angle lists $\pi(6,8,10)/24$ and $\pi(7,8,9)/24$, both of
sum $\pi$, and multiply both by $1-\tau/\pi$, $0<\tau<\pi/2$.
All means within either list are distinct. Their ordered angular
distance in maximum norm is $(\pi-\tau)/24$. In every direction their
supports lie in $[\cos\tau,1]$, so the distance between their two bodies
is at most $1-\cos\tau$. Sending $\tau$ to zero proves the impossibility
of any uniform inverse modulus on the stated class.
\end{proof}

The distance measures proximity to the unit disk for every dimension.

\section{Recovery from finitely many support values}\label{sec:finite}
\subsection{Which data are observed?}
The data are projections maximized over all joint laws with the prescribed
means. Repeated observation of the product under one fixed law need not
identify a profile. For a common fair sign $B$, taking $Z_j=e^{iB\alpha_j}$
makes the product law depend only on $S$. For example, $(\pi/6,\pi/4)$
and $(\pi/5,13\pi/60)$ have the same sum and different profiles.

We use either the left normal in \eqref{eq:negativechamber} or the right
normal with $\vartheta=\alpha_1-\sum_{j>1}\alpha_j\ge0$, using the signs of
\eqref{eq:dominance}. At $\vartheta=0$ on the right assume $d\ge3$.
All angles are interior. Work on a compact set of profiles in one of
these two classes. In the notation of Section~\ref{sec:inverse},
$\vartheta=\sum q_j$, $A=\sum\tan q_j>0$, and $x_j=\tan q_j$.
For the right class we label the largest angle first.

A possible controlled observation uses calibrated local phase elements.
For a common input $\eta$ each element constructs
$Z_j=\exp(i(\gamma_j+B\omega_j))$ by the formulas of the active curve,
where $\Pr(B=\pm1)=(1\pm\eta)/2$. The choice of $\omega_j$ is local
near $q_j$, and the prescribed means are preserved. For a small uniform
range of inputs this yields the actual support at $\psi_0+\Gamma$.
Indeed, after rotation by $e^{-i\gamma_j}$, the spherical step lengths of
the partial products of \emph{any} torus law with these means are
$|\omega_j|$ since $r_j\cos\gamma_j=\cos\omega_j$. On the left their
sum $\Omega$ is below $\pi$. On the right the first length minus the
sum of all the others is $\Omega$. This is nonnegative, since for
$u=\Gamma$ the identities of the feasible curve give
\[
 \Omega_E(u)=\vartheta+\frac{u^2}{2A}+O(u^4),\qquad
 \frac{d\Omega_E}{du}=-\frac{t(u)}{\sqrt{1+t(u)^2}},
 \qquad u=-\sum_j\arcsin(t x_j).
\]
Here $E=(e_1(x),\ldots,e_d(x))$ consists of elementary symmetric
functions. The triangle inequality on the left and reverse triangle
inequality on the right bound the support by
$\varepsilon\cos\Omega_E(u)$. The common sign construction attains
this value. All expansions are uniform by compactness, since $A$
stays positive and the arguments of the inverse sines stay away from
their branch points for small inputs.

As $\Gamma'(0)=-A$, a fixed sufficiently small scan interval $[-b,b]$
covers a common normal window. Maximizing each measured projection over
this scan requires no knowledge of the individual means by the observer.
On a grid containing both endpoints and of maximum step $\Delta$, a
uniform complex response error $\xi$ gives support error at most
$\xi+K_2\Delta^2/8$, with $K_2$ a uniform bound on $|W''(\eta)|$.
At an interior maximum use the vanishing derivative and the nearest
grid point. An endpoint maximum is sampled exactly. The estimates in this section
concern the resulting support data alone. They assume the orientation
is known after normalizing the means. More precisely, if the original
complex means have product of argument $\beta$, the unnormalized support
at $\psi$ is $h(\psi-\beta)$. The sampling bounds use directions relative
to this known angle.

\subsection{One estimate through the change of contact order}
Write $h_E$ for the support as a function of angle at profile $E$ and $\varrho$ for the angular half-width of the observation window. Use maximum norms throughout.
Exact derivatives are not directly observed in a finite measurement problem.
Support values at distinct known directions give an interpolation system
whose column scales reflect the contact order; quantifying its inversion
yields the finite-window estimate.

\begin{theorem}[Finite observations]\label{thm:samples}
On any compact set $K$ in either class above take $s_j=j/d$ for
$1\le j\le d$. For all sufficiently small $\varrho>0$ and all $E,E'\in K$ let
\[
 \mathcal D_\varrho=\max_j|h_E(\psi_0+\varrho\sqrt{s_j})-h_{E'}(\psi_0+\varrho\sqrt{s_j})|.
\]
There are positive constants $c_K,C_K$ such that
\[
 c_K\,b_\varrho\,\varrho^{2d-2}\|E-E'\|_\infty
 \le \mathcal D_\varrho
 \le \sup_{|u|\le \varrho}|h_E(\psi_0+u)-h_{E'}(\psi_0+u)|
 \le C_K b_\varrho\|E-E'\|_\infty ,
\]
where $b_\varrho=1$ on the left and $b_\varrho=\vartheta+\vartheta'+\varrho^2$ on the right.
On the critical right class alone $d-1$ observations suffice, with
$s_j=j/(d-1)$ for $1\le j\le d-1$. There the total power in the lower
estimate is $\varrho^{2d}$. These sample counts are minimal for fixed
directions on relatively open profile patches of the respective
dimensions $d$ and $d-1$.
\end{theorem}

\begin{proof}
Put $P_E(z)=\prod_j(z-x_j)$. For holomorphic $f$ near the roots,
\[
 \sum_j f(x_j)=\frac{1}{2\pi i}\int_{\mathcal C}
 f(z)\frac{P'_E(z)}{P_E(z)}\,dz ,
\]
using positively oriented contours around them. Apply this to
$\arctan z$ and $\arcsin(tz)$ for small $t$. Analytic inversion and
integration in $u$ show that $\Omega_E(u)$ is even and jointly analytic
in $E,u$ locally, including at multiple roots. The coefficients extend
to open coefficient neighbourhoods. For
$F=(\vartheta,p_1,p_3,\ldots,p_{2d-3})$, division of \eqref{eq:inverse-jac}
by the absolute Vandermonde in the $x_j$ gives by continuity
\[
 |\det D_E F|=
 \left(\prod_{\ell=1}^{d-1}(2\ell-1)\right)
 \frac{\prod_{i<j}|x_i+x_j|}{\prod_j(1+x_j^2)}>0.
\]
There are no opposite roots, also at the critical contact.

Write $a_\ell=[u^{2\ell}]\Omega_E(u)$, $0\le\ell\le d-1$.
Then $a_0=\vartheta$. For $1\le\ell\le d-1$, series inversion followed
by integration shows that
$a_\ell$ depends only on $\vartheta,p_1,\ldots,p_{2\ell-1}$ in odd indices
with diagonal derivative
\[
 \frac{\partial a_\ell}{\partial p_{2\ell-1}}
 =-\frac{\binom{2\ell-2}{\ell-1}}
 {2\ell\,4^{\ell-1}(2\ell-1)A^{2\ell}}\ne0 .
\]
For $\ell=1$ this follows from $a_1=1/(2A)$ with $A=p_1$.
For $\ell\ge2$ the coefficient of $t^{2\ell-1}$ in $-u(t)$ is the
inverse-sine coefficient times $p_{2\ell-1}$. With lower moments
fixed, the derivative of $[u^{2\ell-1}]t(u)$ with respect to that
moment is the same inverse-sine coefficient divided by $A^{2\ell}$.
The vector $a$ is injective by the polynomial argument of
Section~\ref{sec:inverse}. Its inverse is Lipschitz on the compact
image, by local invertibility for close pairs and compactness for
separated pairs. On the critical class discard $a_0$, identically zero.

At $u_j=\varrho\sqrt{s_j}$ the Taylor polynomial gives the vector of values
$V\operatorname{diag}(\varrho^{2\ell})a$ with $V_{j\ell}=s_j^\ell$.
Use columns $0,\ldots,d-1$ in the full problem and $1,\ldots,d-1$
in the critical problem. Both matrices are invertible since the nodes
are positive and distinct. The remainder is $O_K(\varrho^{2d})$ in value and
first coefficient derivatives. Its difference at two profiles is thus
$O_K(\varrho^{2d}\|E-E'\|_\infty)$ by a common local ball for nearby points
and the value bound otherwise. Inverting the displayed linear map
costs at most $\|V^{-1}\|_\infty \varrho^{-2d+2}$. Absorbing the resulting
$O_K(\varrho^2)$ relative error proves the lower estimate for $\Omega$
with factor $\varrho^{2d-2}$. The upper estimate for $\Omega$ follows by
analyticity on the same finite cover.

Finally use the difference of cosines. On the left $\sin\Omega$ stays
bounded away from zero. On the right the half-sum of the two angles
is bounded away from $\pi$ and is comparable to $\vartheta+\vartheta'+u^2$.
Its sine is bounded above by a constant times $b_\varrho$ throughout the window
and below by a positive multiple of $b_\varrho$ at each selected node. The
sine of the half-difference is comparable in modulus to the difference.
This proves both estimates. For minimality, support values in fixed
directions depend continuously on profiles, by the disk recursion and
uniform continuity of its centres and radii. On the open stratum of
distinct angles with fixed order, fewer coordinates cannot be injective
by invariance of domain, after padding with zeros. The critical stratum
has one fewer free coordinate.
\end{proof}

The resulting powers describe conditioning on the stated compact classes
rather than global uniform recovery.

\subsection{Resolution near repeated angles}
Fix an interior base profile in one regular regime or on the critical
right class and work locally within that regime or class. Let $k$ be
its largest multiplicity and set $q=2d-2$ at regular contacts, $q=2d$
at critical ones. Fix a sufficiently small compact neighbourhood $K$
in the indicated class. Throughout this comparison take
$0<\varrho\le\varrho_K$ with $\varrho_K$ sufficiently small for
Theorem~\ref{thm:samples} and the local support expansion on $K$.
The largest separation of two compatible profiles in the maximum norm on ordered angles,
with support errors at most $\epsilon$ per sample, is of order
\[
 \min\{1,(\epsilon/\varrho^q)^{1/k}\}.
\]
The same order holds with all support values on the window. Both
profiles may move.

If one profile is fixed at the base with $k\ge2$, the sharp local order
as $\epsilon\downarrow0$ for fixed $\varrho$ in this range is instead
$\sqrt{\epsilon}$, allowing the multiplicities to change.
For each base cluster centred at $x_0$, the sum of $(x-x_0)^2$ over
the perturbed roots in that cluster is analytic in the coefficients by
the contour formula above. It vanishes at the base, so the sampling bound
makes it $O_{\varrho}(\epsilon)$. The roots are real, giving the upper
bound. Conversely, split two equal angles by $+t,-t$. Their signs in
the signed sum coincide, so this preserves the class even at criticality.
All coefficients change by $O(t^2)$ by symmetry. Thus the support error
on the window is $O(t^2)$ and the angular displacement is $|t|$.
This proves the lower bound. No uniformity as the window shrinks is
claimed for the fixed-base comparison.

We now prove the stated rate when both profiles may move.

Indeed Theorem~\ref{thm:samples} bounds coefficient distance by
$O(\epsilon/\varrho^q)$. For coefficient distance $\rho$ and a cluster of
$\ell$ roots, draw disks of radius $M\rho^{1/\ell}$ around the roots of
one profile. On their outer boundaries the cluster factors in $P_E$
have product bounded below in modulus by $M^\ell\rho$, and the other
clusters stay uniformly separated. For sufficiently large $M$,
Rouch\'e's theorem on the components of the union matches the root
counts for the second polynomial. Radii can be perturbed slightly to
avoid tangencies. Component diameters are $O(\rho^{1/\ell})$.
Ordering real roots and taking angles gives the upper estimate.

For sharpness first split each cluster by distinct centred offsets of
size $\tau$ in $x$. In the critical class adjust the simple largest
$x_1$ to maintain $\vartheta=0$. This costs $O(\tau^2)$ by centering.
Use the coordinates $F$ to vary only $p_m$, $m=2d-3$, by
$\lambda\tau^k$ for a fixed sufficiently small nonzero $\lambda$.
For the two polynomials $N_j(z)=\prod_i(1+x_i^{(j)}z)$ the exact identity
\[
 N_2(z)N_1(-z)-N_1(z)N_2(-z)
 =\frac{2\lambda\tau^k}{m}z^m(1+z^2)
\]
follows from the odd logarithmic series, the degree bound and the zero
at $i$. It also holds for the analytic coefficient perturbation before
real-rootedness is checked, by the contour formula. Thus
$V=\partial_{p_m}N$ at the base is nonzero at every root $z_*$ of $N$,
since $N(-z_*)\ne0$. At a cluster of size $\ell$, rescale
$z=z_*+\tau y$ and divide by $\tau^\ell$. The first polynomial tends
to a degree-$\ell$ polynomial with simple real roots. The second has the
same limit for $\ell<k$ and acquires the nonzero constant
$\lambda V(z_*)$ for $\ell=k$. For sufficiently small $|\lambda|$ all
limiting roots stay simple and real. Hence both profiles are physical,
and the ordered angular distance is comparable to $\tau$.

All coefficients of $\Omega$ through order $2d-4$ agree. The uniform
analytic bound on differences then gives support separation
$O(\tau^k \varrho^q)$ on the entire window, using the additional $\varrho^2$
factor at criticality. Take $\tau$ to be a sufficiently small multiple
of $\min\{1,(\epsilon/\varrho^q)^{1/k}\}$ and use the midpoint of the two
observations as common data. This proves sharpness and also explains
the window powers for distinct angles.

\paragraph{Known imbalance near the quartic contact.}
Starting at a critical right profile, increase its largest angle by a
known $\vartheta_0\ge0$ sufficiently small. Work near this shifted profile
with $\vartheta=\vartheta_0$ fixed. The same proof gives the uniform local
pairwise rate
\[
 \min\left\{1,\left(\frac{\epsilon}{\varrho^{2d-2}(\vartheta_0+\varrho^2)}\right)^{1/k}\right\}
\]
from the $d-1$ distinct positive nodes specified in Theorem~\ref{thm:samples}. The column of degree zero drops out because
$a_0=\vartheta_0$ is fixed. The largest root stays simple and separated,
the remaining base clusters are unchanged and $V$ stays nonzero at
every root, uniformly on a small closed interval of $\vartheta_0$. Thus
the splitting and the choice of perturbation size apply uniformly.
The two precision regimes meet at imbalance of order $\varrho^2$.

\section{Sharp recovery with an unknown axis}\label{sec:axis}
Section~\ref{sec:finite} treated finitely many directions relative to a
known axis. We now observe the entire support function on a shrinking
window in fixed external coordinates. We ask how the error in determining
the axis affects the recovery of the individual angles, especially when
several of them coincide.

\subsection{Data and local parameter space}

Let $d\ge3$, $n=d-1$, $q=(\alpha_1,-\alpha_2,\ldots,-\alpha_d)$,
$x_j=\tan q_j$, $\vartheta=\sum q_j$ and $A=\sum x_j$.
The angles lie in $(0,\pi/2)$, with the largest first and the others
ordered. At a base profile $\alpha^*$ with $\vartheta^*=0$ we have
$A_*>0$. Write the active right support for $\vartheta\ge0$ as
\[
 h_{\mathbf a}(u)=\cos\Omega_{\mathbf a}(u),\qquad
 \Omega_{\mathbf a}(u)=\sum_{j=0}^n a_j u^{2j}+O(u^{2n+2}),\qquad
 a_0=\vartheta,\quad a_1=1/(2A).
\]
By the proof of Theorem~\ref{thm:samples}, $\mathbf a=(a_0,\ldots,a_n)$
is an analytic coordinate system for the coefficients of the monic
polynomial with roots $x_j$, even at a repeated root. We may thus take
derivatives on an open neighbourhood in coefficient space. Every admissible
profile is required to give a real-rooted polynomial
$P_{\mathbf a}(X)=\prod_j(X-x_j)$. Let $k$ be the largest multiplicity
in $P_*=P_{\mathbf a^*}$, and set $a=1/(2A_*)$.

Let $\beta$ denote the argument of the product of the means in a local
branch. Observe $H(v)=h_{\mathbf a}(\varrho v-\beta)$ for $|v|\le1$ with
supremum error at most $\epsilon$, where $\varrho\downarrow0$ and
$|\beta|\le c\varrho$ for fixed $0<c<\infty$.
Fix $\lambda\ge0$ and obtain $\alpha^*(\varrho)$ by adding
$\lambda\varrho^2$ to the first base angle. The index $r$ specifies which
coefficients can vary. For $r=1$ the imbalance is
known exactly, $a_0=\lambda\varrho^2$. For $r=0$ the imbalance is locally free within the bounds
$a_0\ge0$ and $|a_0-\lambda\varrho^2|\le w_0$. Assume
\begin{equation}\label{eq:axis-domain}
\begin{gathered}
 \|\alpha-\alpha^*(\varrho)\|_\infty\le w,\quad
 \eta=\epsilon/\varrho^{2d},\quad t=\eta^{1/k},\quad 0<t=o(w),\quad w=o(1),\\
 \epsilon/\varrho^2=o(w_0),\qquad w_0=o(\min(w,\varrho^2))\quad(r=0\text{ only}).
\end{gathered}
\end{equation}
Allow multiplicities to change. For a quantity $Q$ write $R_\epsilon(Q)$
for the infimum, over all functions of the observed data, of the worst
absolute error over these profiles, axes and admissible errors. For vectors
we use the maximum norm and permit estimates outside the parameter class.
For any observation take the midpoint of the range of each coordinate
over compatible alternatives. The largest error is at most half the
diameter of that set of $Q$-values. Conversely, two alternatives with
$\|H-H'\|_\infty\le2\epsilon$ share the observation $(H+H')/2$. Hence
\begin{equation}\label{eq:axis-radius}
 R_\epsilon(Q)=\frac12\sup_{\|H-H'\|_\infty\le2\epsilon}
 \|Q-Q'\|_\infty .
\end{equation}
Both alternatives can move. This distinction matters at a repeated
angle, as the fixed-base comparison in Section~\ref{sec:finite} shows.

\subsection{The constants in the three risks}
For a scaled displacement $b=\beta/\varrho$ put $W(s)=\lambda+as$,
$x=v-b$. The sensitivities in the following finite-dimensional problem
use a single displacement for the whole window.
\begin{equation}\label{eq:axis-price}
\begin{gathered}
 L_b z(v)=W(x^2)\left[-\sum_{j=r}^n z_j x^{2j}+2axz_\beta\right],\\
 C_i(b)=\max_{\|L_bz\|_\infty\le1}|z_i|,\qquad
 C_i[c]=\max_{|b|\le c}C_i(b),\qquad i=n,\beta .
\end{gathered}
\end{equation}
The norm is taken over $|v|\le1$. The columns of $L_b$ are independent,
since the factor $W(x^2)$ can vanish at only one point and the powers
are distinct. Thus the two constants $C_i(b)$ are finite, positive and
continuous in $b$, by maximizing $|z_i|/\|L_bz\|_\infty$ over the unit
sphere. The same constants are the minimum total variations of signed
measures $\mu$ on $[-1,1]$ satisfying $\int L_bz\,d\mu=z_i$ for all $z$.
Indeed, extend the coordinate functional from the image of $L_b$ by
Hahn--Banach and use the representation of the dual of $C[-1,1]$.
This description lets us compare windows without solving every
approximation problem separately.

For a base root $\xi$ of multiplicity
$k$ put
\begin{equation}\label{eq:axis-root}
 B_\xi=\frac{(\partial_{a_n}P_{\mathbf a})(\xi)|_{\mathbf a=\mathbf a^*}}
 {\prod_{x_j^*\ne\xi}(\xi-x_j^*)},\qquad
 D_k=\max_{\operatorname{mult}(\xi)=k}\frac{|B_\xi|^{1/k}}{1+\xi^2}.
\end{equation}
The derivative keeps the evaluation point and all other coordinates fixed.
The factor $(1+\xi^2)^{-1}$ converts a tangent displacement back to an angular displacement. The final factor comes from the periodic band-width bound stated and
proved directly by Shamis and Sodin \cite[Theorem~1.2, (1.7)]{ShamisSodin}.
They also trace the bound to the Deift--Simon inequality
\cite[(1.3) and the discussion following (1.7)]{ShamisSodin}. Define
\begin{equation}\label{eq:axis-band}
 G_k=2^{1-2/k}\max_{0\le j<k}
 \left(\cos\frac{j\pi}{k}-\cos\frac{(j+1)\pi}{k}\right).
\end{equation}
For instance, $G_1=G_2=1$ and $G_3=2^{1/3}$. The comparison applies
to the ordered roots of a monic polynomial at two real levels.
Appendix~\ref{app:bands} proves the passage to the hypotheses of the
band-width bound, including levels with multiple roots.

If the observation axis is unknown, the profile perturbations and the common
shift must be estimated together. The linearized observation map separates
their columns, and comparison of two admissible alternatives reduces the
repeated-angle obstruction to two real polynomial levels.

\begin{theorem}[Two moving alternatives]\label{thm:axis-risk}
Under \eqref{eq:axis-domain}, the quantities in
\eqref{eq:axis-radius}--\eqref{eq:axis-band} satisfy
\begin{equation}\label{eq:axis-risk}
\begin{aligned}
 R_\epsilon(a_n)&\sim C_n[c]\eta,\\
 R_\epsilon(\beta)&\sim C_\beta[c]\,\epsilon/\varrho^3,\\
 R_\epsilon(\alpha)&\sim 2^{1/k-1}G_k D_k C_n[c]^{1/k}\,t.
\end{aligned}
\end{equation}
\end{theorem}

The angle risk separates the resolution of the highest coefficient,
the splitting of a real cluster and the conversion from tangents
to angles. In particular, at a double root the diameter-to-radius
conversion contributes the factor $1/\sqrt2$.

\begin{proof}
\emph{Uniform linearization.}
For two alternatives in \eqref{eq:axis-radius}, write $\Delta$ for the
second value minus the first and let $b'=\beta'/\varrho$. Uniformly,
\[
 \varrho^{-4}(1-H(v))=\tfrac12\big[\lambda+a(v-b)^2\big]^2+o(1).
\]
The condition $t=o(w)$ with $w=o(1)$ implies
$\eta=t^k=o(1)$ and hence $\epsilon=o(\varrho^{2d})$, in particular
$\epsilon=o(\varrho^4)$ for $d\ge3$. Thus the two scaled displacements
differ by $o(1)$. Indeed the limiting values at $v=\pm1$ recover the squares
$(1-b)^2$ and $(-1-b)^2$ by nonnegative square roots, and their
difference determines $b$. Compactness gives the uniform conclusion.

The following linearization holds for any two admissible alternatives
with $b'-b=o(1)$, independently of the distance between their signals.
Set $z_j=\varrho^{2j+2}\Delta a_j$ for $r\le j\le n$ and
$z_\beta=\varrho^3\Delta\beta$. Integrate the derivatives along the
segment in $(\mathbf a,\beta)$, using the analytic continuation even
if the intermediate coefficients do not have all roots real. On this
segment $u=\varrho(v-b+o(1))$ and
\[
 \partial_{a_j}\Omega(u)=u^{2j}+O(u^{2n+2}),\quad
 \frac{\sin\Omega(u)}{\varrho^2}=W((v-b)^2)+o(1),\quad
 \frac{\Omega'(u)}{\varrho}=2a(v-b)+o(1).
\]
Consequently,
\begin{equation}\label{eq:axis-diff}
 \Delta H=L_bz+o(\|z\|_\infty)
\end{equation}
in the uniform norm. In particular the remainder scales with the
parameter difference, even for arbitrarily small observational error.
For pairs in \eqref{eq:axis-radius}, uniform injectivity on $|b|\le c$
gives $\|z\|_\infty=O(\epsilon)$.
Applying the coordinate norms to \eqref{eq:axis-diff} yields
\begin{align*}
 |\Delta a_n|&\le(2 C_n[c]+o(1))\eta,&
 |\Delta\beta|&\le(2 C_\beta[c]+o(1))\epsilon/\varrho^3,\\
 \Delta a_j&=O(\eta\varrho^{2(n-j)})&& (j<n).
\end{align*}
The fixed $a_0$ has zero difference when $r=1$. These bounds prove the
first two upper estimates after division by two. In coefficient norm,
\begin{equation}\label{eq:axis-leading}
 \Delta P=\left.\partial_{a_n}P_{\mathbf a}\right|_{\mathbf a^*}
                \Delta a_n+o(\eta).
\end{equation}

\emph{A nonzero variation at every cluster.}
For a distinct base root $\xi$ let $P_{\mathbf a,\xi}$ be the monic
factor for the roots near $\xi$ and let $\ell$ be its degree.
The contour formula of Section~\ref{sec:finite} for the local power
sums and Newton's identities give analytic dependence of this
factor. Formula~\eqref{eq:axis-leading} holds for it as well.
At $\xi$ the derivative of the factor is $B_\xi$ by the product rule,
using the quotient in \eqref{eq:axis-root} also for $\ell<k$.
It is nonzero. Indeed, varying only $a_n$ fixes $\vartheta$ and the
odd power sums through $p_{2d-5}$, while $p_{2d-3}$ has nonzero
derivative by the triangular formula in the proof of
Theorem~\ref{thm:samples}. The identity for the two polynomials $N_j$
in Section~\ref{sec:finite} then gives $\partial_{a_n}N(-1/\xi)\ne0$.
Here $N(z)=\prod_j(1+x_jz)$, and $P(X)=X^dN(-1/X)$.

\emph{Upper bound for all patterns of splitting.}
A cluster of size $\ell<k$ contributes $O(\eta^{1/\ell})=o(t)$ by
the matching argument of Section~\ref{sec:finite}. For $\ell=k$ pass
to a subsequence on which $\Delta a_n/\eta\to D$ and each distance
between roots of the first factor, divided by $t$, has a limit in
$[0,\infty]$. If all such distances are bounded, let $u$ be the
leftmost root of that factor. In the variable $y$,
\[
 t^{-k}P_{\mathbf a,\xi}(u+ty)\longrightarrow Q(y),\qquad
 t^{-k}P_{\mathbf a',\xi}(u+ty)\longrightarrow Q(y)+B_\xi D
\]
coefficientwise, since $t^k=\eta$ and $u\to\xi$. Both limits are monic
and real-rooted. By Lemma~\ref{lem:bands}, the maximum ordered root
distance in units of $t$ is at most $G_k|B_\xi D|^{1/k}+o(1)$.

Otherwise group the first roots by bounded scaled distance. For each
group, centre at its first root and divide distances by $t$. Draw
disjoint circles of arbitrarily small fixed radius about the distinct
limiting positions within that group. On their boundaries the modulus
of the first factor divided by $t^k$ tends to infinity, owing to at
least one root from another group, and the scaled difference is bounded.
Rouch\'e's theorem matches the counts in every circle. All roots are
accounted for, so the ordered root distance is $o(t)$.
Conversion to angles multiplies distances by
$(1+\xi^2)^{-1}+o(1)$ within a cluster, with order reversed for negative
tangents. Since $|D|\le2C_n[c]$, \eqref{eq:axis-radius} proves the
third upper estimate.

\emph{Real profiles attaining the bounds.}
Fix $|b|<c$ and $z$ with $\|L_bz\|_\infty<1$. These strict inequalities
preserve the suprema by continuity and homogeneity. Start at
$\beta=\varrho b$ and prescribe increments
\[
 \Delta a_j=2\eta\varrho^{2(n-j)}z_j\quad(r\le j\le n),
 \qquad \Delta\beta=2\epsilon z_\beta/\varrho^3.
\]
Thus $\Delta\beta=o(\varrho)$. Start at $a_0=\lambda\varrho^2$ except
when $r=0$ and $\lambda=0$, in which case start at $w_0/2$.
Both final values of $a_0$ are admissible by \eqref{eq:axis-domain}.

In each repeated cluster of the first profile use roots $\xi+t y_j$
with distinct real offsets of sum zero, to be specified below. Leave
the simple smaller angles fixed and set the separated largest angle
to realize the required $a_0$. Centering gives an adjustment to the
latter beyond $\lambda\varrho^2$ of order $O(t^2+w_0)=o(w)$, with
$w_0=0$ for $r=1$. The prescribed increments give the second polynomial
by analytic inversion. Its simple separated roots remain real with
changes $O(\eta)$. In each repeated cluster with $\ell<k$ the rescaled
factor has the same limit as the first, with simple real roots, since
$\eta=o(t^\ell)$.

For $\ell=k\ge2$ the two limiting factors centred at $\xi$ are
$Q(y)=\prod_j(y-y_j)$ and $Q(y)+D_\xi$, where $D_\xi=2B_\xi z_n$.
For $D_\xi=0$ use any distinct centred offsets. Otherwise for fixed
$\sigma>0$ take
\[
 H_\xi=(1+\sigma)|D_\xi|/2,\qquad
 Q(y)=H_\xi T_k\!\left(\frac{y}{(2^{k-1}H_\xi)^{1/k}}\right)-D_\xi/2 ,
\]
where $T_k(\cos u)=\cos(ku)$. This polynomial is monic with centred
roots. Both levels of $T_k$ are strictly between $-1$ and $1$, so
both limiting factors have simple real roots. The nearby polynomials
therefore give real profiles. All displacements are $O(t)+o(w)=o(w)$.

For the constructed pair, $b'-b=\Delta\beta/\varrho
=2\epsilon z_\beta/\varrho^4=o(1)$ by the prescribed increments.
Thus \eqref{eq:axis-diff} gives $\Delta H=2\epsilon L_bz+o(\epsilon)$,
so $\|\Delta H\|_\infty<2\epsilon$ by the strict choice of $z$.
For the angle risk, choose $|z_n|$ arbitrarily close to $C_n[c]$ and a
cluster maximizing $D_k$. Let $\varrho\downarrow0$ and then
$\sigma\downarrow0$. The limiting ordered root displacements attain
the Chebyshev bound of Lemma~\ref{lem:bands}, giving angular separation
arbitrarily close to $G_kD_k(2C_n[c])^{1/k}$ in units of $t$.
For $k=1$ this follows directly from \eqref{eq:axis-leading} at simple
roots. For each scalar risk choose $z$ near the corresponding coordinate
maximum and use the same construction. Division by two in
\eqref{eq:axis-radius} gives all lower bounds.
\end{proof}

The sharp constants describe the local minimax costs for the specified
observation model.

\section{How a displaced window affects recovery}\label{sec:window}
For the centred interval, reflection eliminates the odd term in
\eqref{eq:axis-price} without increasing the norm. Thus
\begin{equation}\label{eq:central-price}
 C_n(0)=\frac{1}{M},\qquad
 M=\min_{R}\|W(s)s^r R(s)\|_{[0,1]},
\end{equation}
where $R$ runs over monic polynomials of degree $n-r$.
This also gives the leading coefficient norm for a known axis at the
centre, for which the odd column is absent. With the axis unknown the
worst location depends on the quantity being estimated.

A displaced window changes the relation between the even shape columns and
the odd axis column. The constrained interpolation and its dual signed
measures compare these two costs, so the worst window for the shape need not
be the worst for the axis.

\begin{theorem}[Shape and axis]\label{thm:window}
For both $r=0$ and $r=1$, every $\lambda\ge0$ and every $d\ge3$,
\begin{equation}\label{eq:strict-centre}
 C_n(b)<C_n(0)\quad (b\ne0),\qquad C_n[c]=C_n(0)\quad(c>0).
\end{equation}
For $0<c<1$ put $u=1-c$, $T=(1+c)/u$, $q=au^2/(\lambda+au^2)$
and $K=1/2+q$. Write $[z]_+=\max(z,0)$ and set
\[
 \Phi(c)=T(1-q+qT^2)\,[K T(T^2-1)-1]_+.
\]
For either $r$, if $\Phi(c)\le1$, then
\begin{equation}\label{eq:axis-cost}
 C_\beta[c]=\frac{1}{2a(1-c)(\lambda+a(1-c)^2)} .
\end{equation}
For $d=3$ and $r=1$ the condition is also necessary.
The largest $c$ for which the formula holds simultaneously for
all $a>0$, $\lambda\ge0$, $d\ge3$ and $r\in\{0,1\}$ is
\[
 c_*=\frac{T_*-1}{T_*+1},\qquad 3T_*^6-3T_*^4-2T_*^3-2=0,\quad T_*>1 .
\]
\end{theorem}

For example, $c=1/8$ is admissible for every $\lambda$. At $\lambda=0$
the ratio $C_\beta[c]/C_\beta(0)$ is then $(1-c)^{-3}$. Here
$C_\beta(0)$ describes sensitivity to an unknown displacement linearized
at zero. If the axis is known exactly, its risk is zero.
The strict comparison in \eqref{eq:strict-centre} concerns only the
centre and does not imply monotonicity in $|b|$.

\begin{proof}[Proof of Theorem~\ref{thm:window}]
We estimate the costs of recovering the axis and the ordered angles separately.
\subsection{The cost of estimating the axis}
By reflection take $0\le b\le c$. Subtract the observations at
$x=\pm u_b$, $u_b=1-b$, to cancel all even terms. Thus
\[
 C_\beta(b)\le U(b):=\frac{1}{2au_b(\lambda+au_b^2)}.
\]
Since $U$ is strictly increasing, it suffices to attain $U(c)$ at
$b=c$. With the notation of the theorem, put $y=x/u\in[-T,1]$ and
\[
 V(y)=1-q+qy^2,\qquad J(y)=V(y)[y+K y^2(y^2-1)] .
\]
Both the $x^2$ and $x^4$ columns occur, so $J$ lies in the image
of $L_c$ with axis coefficient $U(c)$. For $0\le y<1$,
\[
 \frac{1-V(y)[y+Ky^2(1-y^2)]}{1-y}
 =1+qy(1+y)-V(y)Ky^2(1+y)
 \ge1-\tfrac12y^2(1+y)\ge0.
\]
This covers both signs for $|y|\le1$. For $1<y\le T$ we have
\[
 \frac{1+J(-y)}{y-1}=V(y)Ky^2(1+y)-1-qy(1+y)
 \ge\tfrac12y^2(1+y)-1\ge0 .
\]
For the opposite inequality,
\[
 [J(-y)]_+=yV(y)[K y(y^2-1)-1]_+ .
\]
Both factors are nonnegative and nondecreasing on $[1,T]$. Hence
$\|J\|_{[-T,1]}\le1$ exactly when $\Phi(c)\le1$, proving sufficiency.

Suppose $d=3$, $r=1$ and equality holds in \eqref{eq:axis-cost}.
By compactness and strict increase of $U$, after reflection and a
choice of sign an extremizer must have $b=c$ and $z_\beta=U(c)$.
Its polynomial has the form $P(y)=V(y)[y+A y^2+B y^4]$.
Equality in the two-point bound forces $P(\pm1)=\pm1$, so $A+B=0$.
Since $-1$ is an interior minimum, $0=P'(-1)=2q+1-2B$.
Thus $P=J$, proving necessity.

For fixed $T>1$, both factors in $\Phi$ are nondecreasing in $q$.
The worst case is $q=1$, attained at $\lambda=0$. The resulting
$T^3[\tfrac32T(T^2-1)-1]_+$ increases strictly from zero to infinity
once positive. Equating it to one gives the unique $T_*>1$ above.
At $T=9/7$ it equals $64881/117649<1$.

\subsection{Alternation and the odd column}
Put $m=n-r+1$ and $w(s)=W(s)s^r$. A minimizing monic polynomial
in \eqref{eq:central-price} exists by finite-dimensional norm
equivalence. Its weighted values alternate between $\pm M$ at
$m$ ordered points $s_1<\cdots<s_m$ with positive weight. Indeed,
if fewer alternating contacts occur, place a simple zero in each
gap where the signs of successive extreme sets change. With the
appropriate overall sign this polynomial of degree at most $m-2$
has the same signs as the minimizing polynomial on the extreme set.
Subtracting a small multiple strictly decreases the norm, by compactness.
This alternation and uniqueness also follow from the weighted
Bojanov--Chebyshev theorem \cite[Theorem~6.1]{FNR} with $m-1$
unit exponents. The weight is continuous and positive on $(0,1)$.
Interpolation gives weights
\[
 q_i=\frac{1}{w(s_i)\prod_{j\ne i}(s_i-s_j)},\qquad
 \sum_i|q_i|=\frac1M .
\]
The sum follows from the alternating signs and the leading coefficient
one. For any other set of distinct nodes of positive weight the sum is
at least $1/M$ by testing the minimizer. Thus $s_m=1$, since moving
the final node to the right strictly decreases every absolute weight.

On $[-1-b,1-b]$ for $0\le b\le1-\sqrt{s_{m-1}}$, all nodes except
the last have both signs of $\sqrt{s_i}$ available. A zero node needs
no reflection. The last node can be placed at $-1$. The odd contributions
without the common factor $2a$ have absolute values
$B_i=|q_i|W(s_i)\sqrt{s_i}$. With $u=s_{m-1}>0$,
\[
 \frac{B_{m-1}}{B_m}
 =u^{1/2-r}\prod_{j=1}^{m-2}\frac{1-s_j}{u-s_j}
 \ge u^{1/2-r-(m-2)}>1.
\]
Here $m\ge3$ for $r=0$ and $m\ge2$ for $r=1$.
Split the weights before the penultimate one equally between the
two signs and split the penultimate weight to cancel the last odd
contribution. The even part and total variation are unchanged.
Up to an overall sign, the resulting measure extracts $z_n$ in
\eqref{eq:axis-price}. This gives a first comparison near the centre.

\subsection{Reflecting a single node for known imbalance}
In this part of the proof $r=1$. Put $L=\lambda/a$ and write
\[
 m_L(b)=\frac1{a C_n(b)}
 =\min_{R,\omega}\big\|(L+x^2)Q(x)\big\|_{[-1-b,1-b]},\qquad
 Q(x)=x^2 R(x^2)+\omega x ,
\]
where $R$ is monic of degree $n-1$. Let $M_L=m_L(0)=M/a$.
Use the central nodes above with weights now computed for
$w(s)=s(L+s)$, so $\sum|q_i|=1/M_L$.
It suffices by symmetry to prove $m_L(b)>M_L$ for $b>0$.

For $0<b\le1-\sqrt{s_1}$ replace only the last node by $(1+b)^2$.
All the new absolute weights are strictly smaller. For the new nodes
and weights, still denoted by $s_i,q_i$, set
$B_i'=q_i(L+s_i)\sqrt{s_i}$. Their sum is the divided difference of
$s^{-1/2}$ at the $n$ nodes, so
\[
 \sum_i B_i'=\frac{(-1)^{n-1}}{\pi}
  \int_0^\infty \frac{t^{-1/2}}{\prod_i(t+s_i)}\,dt .
\]
This follows by partial fractions and
$\int_0^\infty t^{-1/2}/(t+s)\,dt=\pi/\sqrt s$.
Replacing $t+s_j$ by $s_j-s_1$ for $j>1$ strictly increases the
absolute integral, including the factor $1/\pi$, to $|B_1'|$.
Thus $0<\sum B_i'/B_1'<1$. Starting with every node at $-\sqrt{s_i}$,
move the fraction $(\sum B_i')/(2B_1')$ of the first weight to
$+\sqrt{s_1}$. The odd column cancels. Evaluation on $(L+x^2)Q(x)$
now gives one with total variation strictly below $1/M_L$.
This proves the assertion in the indicated range.

We shall use the superadditivity on positive vectors of
\[
 \mathcal H(z)=\left(\sum_i c_i/z_i\right)^{-1}
 =\min_{\sum_i v_i=1}\sum_i z_i v_i^2/c_i,\qquad c_i>0.
\]
The identity follows from Cauchy--Schwarz, and the minimum of these
linear functions is superadditive. The zero vector is included by
continuity.

\subsection{Three angles}
Here $n=2$. The trial polynomial $R(s)=s-8/9$ gives
\[
 M_L\le1/9+16L/81
\]
by maximizing $s^2|s-8/9|$ and $s|s-8/9|$ separately.
For the minimizer $R(s)=s-u_*$, alternation gives $s_1<u_*<1$.
Testing at one in the preceding bound gives $u_*>1/2$.
The interior extremum maximizes $s(L+s)(u_*-s)$ on $[0,u_*]$,
so $s_1\ge u_*/2>1/4$. Thus $b_0=1-\sqrt{s_1}<1/2$.

For $b_0\le b\le1/2$ use the same reflection with nodes
$(1-b)^2,(1+b)^2$. Writing $U(y)=y^2(L+y^2)$ gives
\[
 m_L(b)\ge F_L(b)=\frac{4b}{1/U(1-b)+1/U(1+b)} .
\]
The function $\log U$ is strictly concave for $y>0$ since its second
derivative is $-2/y^2+2(L-y^2)/(L+y^2)^2<0$. A sum of log-convex
functions is log-convex by H\"older's inequality, so $\log F_L$ is
concave. At $b_0$ the preceding construction gives $F_L(b_0)>M_L$.
At $1/2$ superadditivity applied to $y^4+Ly^2$ yields
$F_L(1/2)\ge81/656+9L/20>M_L$.

For $b\ge1/2$ put $t_i=b-1/2+u_i$ with
$(u_1,u_2,u_3)=(3/4,5/4,3/2)$. All $-t_i$ lie in the window.
The second divided difference of $Q(-t)/t=t^3-u t-\omega$
for $R(s)=s-u$ is $\sum_i t_i$. Hence
\[
 m_L(b)\ge
 \frac{\sum_i t_i}{\sum_i[t_i(L+t_i^2)\prod_{j\ne i}|t_i-t_j|]^{-1}} .
\]
The right side increases under the common translation of the nodes.
At $b=1/2$, superadditivity applied to $t_i^3+Lt_i$ gives the lower
bound $70875/242944+315L/1216>1/9+16L/81$. All these rational
bounds merely compare the norms at explicit nodes. This proves
\eqref{eq:strict-centre} in dimension three.

\subsection{Four or more angles}
Put $D=2^{2d-1}$, $\gamma=\cos(\pi/(2n))$.
The polynomial $T_n((1+\gamma)s-\gamma)$ vanishes at zero and
has leading coefficient $2^{n-1}(1+\gamma)^n$. Normalize it to a
monic polynomial of the form $sR(s)$ to obtain
\begin{equation}\label{eq:central-trial}
 D M_L\le 4(1+L)\sec^{2n}(\pi/(4n))<5(1+L).
\end{equation}
Indeed, convexity of $-\log\cos u$ implies the secant factor decreases
with $n$, and $4\sec^6(\pi/12)=4(8-4\sqrt3)^3<5$.

Return to the original central nodes and weights for $s(L+s)$.
Differentiating their minimal sum of absolute weights in the
interior variable $s_1$ gives
\[
 \frac1{s_1}+\frac1{L+s_1}
 =\sum_{j>1}\frac{1+|q_j/q_1|}{s_j-s_1}>
 \frac{n-1}{1-s_1}.
\]
Thus $s_1<2/d$. In the remaining range
$1-\sqrt{s_1}<b\le1$, write $B=1+b>2-1/\sqrt2$.
Use the nodes and interpolation weights
\[
 y_i=\sin^2\frac{i\pi}{2d},\qquad
 l_i=\frac{1}{\prod_{0\le j\le d,\ j\ne i}(y_i-y_j)}
 \qquad(0\le i\le d).
\]
Here $|l_i|=D/d$ in the interior and $D/(2d)$ at the endpoints.
Indeed the nodal polynomial is proportional to
$s(s-1)T_d'(2s-1)$, whose derivative has constant absolute value
at the interior nodes and twice that value at the endpoints, by
the Chebyshev differential equation. Interpolating $T_d(2s-1)$ fixes
the common factor. Delete $y_0=0$ and let $p_i=y_i l_i$ be the
leading coefficient weights on the remaining nodes. Put
\[
 u=-\frac{\sum_{i=1}^d p_i\sqrt{y_i}}{\sum_{i=1}^d p_i/\sqrt{y_i}}
 =\frac{\int_0^\infty t^{1/2}\prod_{i=1}^d(t+y_i)^{-1}\,dt}
 {\int_0^\infty t^{-1/2}\prod_{i=1}^d(t+y_i)^{-1}\,dt} .
\]
The second expression follows by the same partial fractions as before
using $\sum p_i=0$ and $y_i/(t+y_i)=1-t/(t+y_i)$.
It gives $0<u\le1/(2d-3)$. Indeed, relative to density proportional
to $t^{-1/2}(1+t)^{-d}$ the weight $\prod_i(1+t)/(y_i+t)$ decreases,
so normalization can only decrease the mean of $t$, by the sign of
the covariance. The initial mean equals $1/(2d-3)$ by integrating
the derivative of $t^{1/2}(1+t)^{1-d}$.

All $-B\sqrt{y_i}$ are in the window. Set $\beta_i=l_i(y_i+u)$,
$1\le i\le d$. Then
\[
 \sum_{i=1}^d\beta_i Q(-B\sqrt{y_i})=B^{2n}.
\]
Indeed the odd term vanishes by construction, while the even part
extracts the leading coefficient of $B^2(s+u)R(B^2s)$ on the
reduced grid. For $S_0=\sum|\beta_i|$ and $S_1=\sum|\beta_i|/y_i$
we have
\[
 \frac{S_0}{D}\le\frac12+u\le\frac7{10},\qquad
 \frac{S_1}{D}\le 1+\frac{4d^2-1}{6d}u
 \le 1+\frac{2d}{3(2d-3)}\le\frac{23}{15}.
\]
The first bound uses symmetry. The second uses
$\sum_{i=1}^{d-1}1/y_i+1/2=(4d^2-1)/6$, obtained from
$\sum_{j=0}^{2d-1}\csc^2(x+j\pi/(2d))=4d^2\csc^2(2dx)$ by
subtracting the $j=0$ term and letting $x\to0$. This last identity
follows by two logarithmic derivatives of the sine product.
By superadditivity,
\[
 Dm_L(b)\ge
 \frac{D B^{2n}}{\sum_i|\beta_i|/(L+B^2y_i)}
 \ge \frac{10}{7}L B^{2n}+\frac{15}{23}B^{2d}
 >5(1+L),
\]
since $(2-1/\sqrt2)^6>7/2$ and $(2-1/\sqrt2)^8>23/3$.
This proves strictness by \eqref{eq:central-trial}.

Finally suppose $b\ge1$. On the extrema of $T_m$ the functional
$[v^m]-[v^{m-1}]$ has norm $2^{m-1}$ for $m\ge2$. Lagrange
interpolation multiplies the leading coefficient weights by $1-v_i$
because the nodes sum to zero. Their absolute values were symmetric
and their sum before this multiplication was $2^{m-1}$. Apply the
bound to $Q(v-b)$ and $(L+(v-b)^2)Q(v-b)$ in degrees $2n$ and $2d$.
The two leading coefficients in each case are $1,-mb$.
Since $L+x^2\ge L$, this gives
\[
 Dm_L(b)\ge\max\{1+2db,4L(1+2nb)\}
 \ge\max\{9,28L\}>5(1+L),
\]
where $5/9+5/28<1$. This finishes the case $r=1$.

\subsection{Locally free imbalance: the second contact}
Now $r=0$. By reflection take $b>0$. The axis calculation used
$q=au^2/(\lambda+au^2)$. In the rest of the proof set
$q=\lambda/a\in[0,\infty)$ and write
\[
 m_q(b)=\frac{1}{aC_n(b)}
 =\min_{R,w}\|(q+x^2)(R(x^2)+wx)\|_{[-1-b,1-b]},\qquad M_q=m_q(0),
\]
where $R$ is monic of degree $n=d-1$ with free constant term and
$w$ is real. At the centre the preceding alternation argument gives
$P_q(s)=(q+s)R_q(s)$ with
$P_q(s_i)=\varepsilon_i M_q$, $\varepsilon_i=(-1)^{n+1-i}$,
at $0\le s_1<\cdots<s_{n+1}=1$. The alternating signs follow from
interpolation. Equality in the interpolation bound forces every
minimizer to have these same values, so $R_q$ is unique.

We need only $s_2\le\sin^2(\pi/d)$. If $s_1>0$, then
$s_1,\ldots,s_n$ exhaust the zeros of $P_q'$ and are simple.
Continue the interval to the left until the value is
$-\varepsilon_1 M_q$. This is possible by monotonicity to the left
of $s_1$ and the zero at $-q$. Full alternation on the extended
interval identifies the monic rescaling of $T_d$ by interpolation.
The leftmost zero is $-q$, since the other $n$ zeros lie between
the original contacts. With $\gamma=\cos(\pi/(2d))$ the affine
argument is $1-(1-s)(1+\gamma)/(1+q)$, giving
\[
 s_i=1-\frac{(1+q)(1+\cos(i\pi/d))}{1+\gamma}
 \quad(1\le i\le n).
\]
This proves the bound for $s_2$ and includes the case $s_1=0$,
$P_q'(0)=0$. Conversely this polynomial is feasible and alternates
on $[0,1]$ for $0\le q\le q_*=(1+\gamma)/(1+\cos(\pi/d))-1$.
For larger $q$ we must have $s_1=0$ and $P_q'(0)\ne0$.

On this last branch each interior contact is a simple zero of
$P_q'$. Multiplicity at least three would exceed the degree budget.
There is no other interior critical point, since at most one simple
zero remains and the derivative has the same sign leaving one contact
and approaching the next. The contacts depend smoothly on $q>q_*$
and continuously from the right at $q_*$. Indeed, in the homogeneous
linearization with $q$ fixed,
$(q+s_i)\Delta R(s_i)=\varepsilon_i\Delta M$ with $\deg\Delta R<n$.
Multiplication by $\ell_i/(q+s_i)$, where
$\ell_i=1/\prod_{j\ne i}(s_i-s_j)$, and summation give
$\Delta M=0$, then $\Delta R=0$. Linearized stationarity gives
$\Delta s_i=0$ at the interior contacts. This proves invertibility.
Locally the positive lower bound on the weight bounds the coefficients
of minimizers. Uniqueness identifies each subsequential limit, and
adjacent contacts cannot coalesce since their values are opposite
and nonzero. This also justifies continuation to $q_*$.

A dot denotes differentiation in $q$ at fixed argument. Since the
ends are fixed and interior contacts stationary, interpolation gives
\[
 h=\frac{\dot M_q}{M_q}=
 \frac{\sum_i|\ell_i|/(q+s_i)^2}{\sum_i|\ell_i|/(q+s_i)}>0,\qquad
 \dot P_q-hP_q=-h\prod_i(s-s_i).
\]
Indeed $\dot P_q=R_q+(q+s)\dot R_q$ and $\deg\dot R_q<n$.
Differentiating stationarity now yields
$\dot s_i=h\prod_{j\ne i}(s_i-s_j)/P_q''(s_i)<0$
at each interior contact. The two signs are opposite by alternation.
This proves the asserted bound on $s_2$ throughout.

\paragraph{Cancellation at one contact.}
For distinct $0\le u_1<\cdots<u_{n+1}$ write
$l_i=1/\prod_{j\ne i}(u_i-u_j)$ and $B_i=l_i\sqrt{u_i}$.
Then $0<\sum_i B_i/B_2<1$. Indeed the integral for the square root
obtained by integrating $t^{-1/2}u/(t+u)$ and dividing by $\pi$,
followed by partial fractions, gives
\[
 \sum_i B_i=\frac{(-1)^{n+1}}{\pi}
  \int_0^\infty\frac{\sqrt t}{\prod_i(t+u_i)}\,dt .
\]
This has the sign of $B_2$. Replacing $t+u_1$ by $t$ and $t+u_j$
by $u_j-u_2$ for $j>2$ increases the absolute value strictly to
$1/(\sqrt{u_2}\prod_{j>2}(u_j-u_2))\le |B_2|$. Even when $u_1=0$, at least one $j>2$ exists and its replacement is strict for every $t>0$.
For $0<b\le1-\sqrt{s_2}$ set $u_i=s_i$ for $i\le n$ and
$u_{n+1}=(1+b)^2$. Put weights $l_i/(q+u_i)$ at $-\sqrt{u_i}$.
All $q+u_i$ are positive even for $q=0$, when $s_1>0$.
Move the fraction $(\sum_i B_i)/(2B_2)$ of the second weight
to $+\sqrt{u_2}$. This cancels the sole odd column, preserves the
even moments and leaves total variation unchanged. Moving the last
node outwards strictly decreased every absolute interpolation weight.
The resulting measure $\mu$ has total variation strictly below $1/M_q$
and integrates every admissible weighted polynomial to one.
Hence $m_q(b)\ge 1/\|\mu\|_{\mathrm{TV}}>M_q$.

\subsection{Locally free imbalance: remaining displacements}
Write $D=2^{2d-1}$. The leading and next coefficient argument above
applies for every $b>0$ to both the product and its monic factor of
degree $2n$. Hence
\[
 Dm_q(b)\ge\max\{1+2db,4q(1+2nb)\}.
\]
The central norm $M_q$ is nondecreasing and $M_q/q$ is nonincreasing
for $q>0$ by pointwise comparison of weights.

For $d\ge4$ test the centre at $q=1/3$ with the monic polynomial
\[
 R(s)=2^{1-2n}\sum_{k=0}^n(k+1)(-1/3)^k T_{n-k}(2s-1).
\]
With $2s-1=\cos\varphi$ and $z=-e^{-i\varphi}/3$ we have
$q+s=3|1-z|^2/4$. Put $S_n(z)=\sum_{k=0}^n(k+1)z^k$.
Then $R(s)=2^{1-2n}\operatorname{Re}(e^{in\varphi}S_n(z))$ and
$(1-z)^2S_n(z)=1-(n+2)z^{n+1}+(n+1)z^{n+2}$. Thus
\[
 DM_{1/3}\le3\left(1+\frac{n+2}{3^{n+1}}+
 \frac{n+1}{3^{n+2}}\right)\le\frac{262}{81}<\frac{23}{7},
\]
using $n\ge3$. At $b\ge2/7$ the first lower bound is at least
$23/7$, and the second at $q=1/3$ is at least $76/21$.
Use the first for $q\le1/3$ and the second for $q\ge1/3$ by the
two weight comparisons. This overlaps the preceding range because
$1-\sqrt{s_2}\ge1-1/\sqrt2>2/7$.

\paragraph{Three angles.}
Now $n=2$. Write the central nodes as $z_*,U,1$.
We have $b_0=1-\sqrt U>1/8$ since $U\le3/4$.
For any $q\ge0$, rescale $T_3(1-(1-s)(1+\sqrt3/2)/(1+q))$
to be monic. It vanishes at $-q$ and its argument stays in
$[-1,1]$ on $[0,1]$, giving
\[
 32M_q\le\sec^6(\pi/12)(1+q)^3<\tfrac54(1+q)^3.
\]
At $b\ge1/3$ the lower bound is $32m_q(b)\ge\max(3,28q/3)$.
At $q=9/28$ the central upper bound is strictly below $3$.
The same two weight comparisons cover all $q$ in this range of $b$.

For $1/8\le b\le1/3$ put $X=(1-b)^2$, $Y=(1+b)^2$ and
$z=\theta X$, where $\theta=0$ or $1/4$ and $q+z>0$. Define
\[
 F_q(z,X,Y)^{-1}=
 \sum_{u\in\{z,X,Y\}}\frac{1}{(q+u)\prod_{v\in\{z,X,Y\},\,v\ne u}|u-v|}.
\]
Then $m_q(b)\ge F_q(z,X,Y)$. Split the first interpolation weight
equally over its two signs, keeping a zero node single. The middle
weight can cancel the odd contribution at $-\sqrt Y$, since the
ratio of their absolute contributions is
$\sqrt{X/Y}(Y-z)/(X-z)\ge\sqrt{Y/X}>1$.

For fixed $\theta$, $F_q$ is log concave in $b$. Each denominator
is log concave. In the first two, the factor $X-z$ offsets the upper
bound $2/(1-b)^2$ on the second log derivative of
$q+h(1-b)^2$ for $h\ge0$. In the third, $Y-X=4b$ offsets
$2/(1+b)^2$ for $q+Y$. Also $Y-z$ factors into two positive
linear factors. The sum of reciprocals is log convex by H\"older's
inequality, so endpoint comparisons suffice.

If $q\ge1/4$ then $q>q_*$, hence $z_*=0$.
Now $P_q(s)-M_q=s(s-1)(s-e)$ with $e=P_q'(0)\le0$.
The derivative at $1/2$ and $2/3$ equals $-1/4$ and $-e/3$,
respectively, so $1/2\le U\le2/3$. Thus $1/8<b_0<1/3$.
Take $\theta=0$ on $[b_0,1/3]$. Since $F_q(0,U,1)=M_q$, moving
only the last node outwards gives $F_q(0,U,(1+b_0)^2)>M_q$.
At $1/3$ we have $X=4/9$, $Y=16/9$, and
\[
 XY=64/81>U,\qquad (q+X)X(Y-X)=(q+4/9)16/27
 >(q+2/3)/4\ge(q+U)U(1-U).
\]
Also $(q+Y)Y(Y-X)>(q+1)(1-U)$. All three denominators
strictly exceed their central counterparts, giving $F_q>M_q$.

If $0\le q\le1/4$ use $\theta=1/4$. For positive $c_i,u_i$
the identity
\[
 \left(\sum_i c_i/u_i\right)^{-1}
 =\min_{\sum_i v_i=1}\sum_i u_i v_i^2/c_i
\]
gives superadditivity in the weights. Splitting each $q+u$ into
$u$ and $q$ on the same three nodes gives
\[
 32F_q\ge32F_0+16q(X-z)(Y-X).
\]
At $1/8$ and $1/3$ the right side equals, respectively,
$194481/88064+(147/32)q$ and $2048/1377+(64/9)q$.
Both exceed $7/5+(9/2)q$, which exceeds $5(1+q)^3/4$
by convexity and comparison at $0$ and $1/4$.
Thus $m_q(b)>M_q$ also in this last case, completing the proof.
\end{proof}

Thus in both models the first and third lines of \eqref{eq:axis-risk}
use $C_n[c]=C_n(0)$ for every $c>0$. In these asymptotics both $c$
and $\lambda$ are fixed as $\varrho\downarrow0$. The local assumptions on the
imbalance, including the width $w_0$ for $r=0$, are unchanged.
For $0<c<1$, the condition $\Phi(c)\le1$ suffices for
\eqref{eq:axis-cost} in both models. Its necessity was proved here
only for $d=3$ and $r=1$.
In particular, \eqref{eq:axis-cost} holds for $0<c\le c_*$ in both
models. For $c_*<c<1$ it fails already for $d=3$, $r=1$ and $\lambda=0$.
For every $c>0$ the variational formula \eqref{eq:axis-price} uses the
whole window. A numerical test on a finite grid in $v$ enforces the
constraints only at the sampled points.

\section*{Conclusion and scope}\addcontentsline{toc}{section}{Conclusion and scope}
The scalar phase model and the Gram-path representation agree at the level
of the final observable. The angular geometry then leads to support-function
identification, while critical contact and repeated angles explain distinct
sources of poor conditioning. The inverse and minimax statements depend on
the indicated observation model and compactness or local assumptions. In the
full-disk regime the body by itself does not identify the profile.

\appendix
\section{From two real levels to spectral bands}\label{app:bands}
We record the exact normalization of the Shamis--Sodin bound
\cite[Theorem~1.2, (1.7)]{ShamisSodin} for the two real levels
arising in Theorem~\ref{thm:axis-risk}.

The two polynomial levels arising in the inverse risk have a prescribed
vertical separation. A spectral-band estimate at precisely that
normalization gives a sharp bound on the corresponding ordered root
displacement; the Chebyshev polynomial tests equality.

\begin{lemma}[Two levels]\label{lem:bands}
Suppose two monic polynomials of degree $k$ differ by a constant of
absolute value $D_0$. If all their roots are real, the ordered roots
differ by at most $G_kD_0^{1/k}$ in maximum norm, counting multiplicity.
The bound is sharp.
\end{lemma}

\begin{proof}
The cases $k=1$ and $D_0=0$ are immediate. Otherwise rescale the
variable by $D_0^{1/k}$ and divide the polynomials by $D_0$.
This reduces the comparison to $P$ and $P-1$.
Put $\Delta=4P-2$. In this proof only, $A$ denotes the product
$A_{\mathrm{prod}}=1/4$ of the off-diagonal entries over one period.
Its geometric mean is $A_k=A_{\mathrm{prod}}^{1/k}$ in the notation
of \cite{ShamisSodin}. We construct a real periodic Jacobi
matrix with discriminant $\Delta$ and product of its positive
off-diagonal coefficients equal to $A$. Its period need not be minimal.

The roots $\mu_1<\cdots<\mu_{k-1}$ of $P'$ are real and simple.
Indeed, for a real-rooted polynomial each multiple critical point
is a root, by counting roots of the derivative between consecutive
distinct roots and at repeated roots. A multiple critical point here
would belong to both levels. Each monotonicity interval covers both
levels, counting an endpoint shared by two intervals once on each.
Thus local maxima of $\Delta$ are at least $2$ and minima at most $-2$.
Put $D(X)=\prod_i(X-\mu_i)$. Polynomial division gives
\[
 \frac{A\Delta(X)}{D(X)}=X-b_k-\sum_i\frac{r_i}{X-\mu_i},
 \qquad r_i=-\frac{A\Delta(\mu_i)}{D'(\mu_i)}
 \ge\frac{2A}{|D'(\mu_i)|}.
\]
The rightmost critical point is a minimum, which fixes the alternating
signs. Choose $u_i,v_i>0$ with $u_i+v_i=r_i$ and
$u_iv_i=A^2/D'(\mu_i)^2$. Equality in the bound just gives $u_i=v_i$.

Set $a_k=(\sum_i u_i)^{1/2}$. Orthonormalize $1,X,\ldots,X^{k-2}$
on the points $\mu_i$ with weights $u_i/a_k^2$ and positive leading
coefficients. In this basis multiplication by $X$ is a real tridiagonal
matrix $J_0$ with positive off-diagonal entries $a_1,\ldots,a_{k-2}$.
Its characteristic polynomial is $D$. Write $B=\prod_{j=1}^{k-2}a_j$
with empty product one and set $a_{k-1}=A/(Ba_k)$.

For $G=(XI-J_0)^{-1}$ the residues of $G_{11}$ are $u_i/a_k^2$.
The cofactor formula gives $G_{1,k-1}=B/D$. Each residue of $G$ is
a rank-one orthogonal projection. It follows that the residues of
$a_{k-1}^2G_{k-1,k-1}$ are $A^2/(u_iD'(\mu_i)^2)=v_i$. Matching
the polynomial part and the residues yields
\[
 A\Delta(X)=D(X)\big(X-b_k-a_k^2G_{11}-a_{k-1}^2G_{k-1,k-1}\big).
\]
Adjoin the last site with diagonal $b_k$ and coupling vector
$a_{k-1}e_{k-1}+e^{i\phi}a_ke_1$. The Schur complement gives the
characteristic polynomial $A(\Delta(X)-2\cos\phi)$, since the cross
term after multiplication by $D$ is $2a_{k-1}a_k B\cos\phi$.
For $k=2$ the couplings add at the same site. This is the period cell
with boundary phase $\phi$. Equivalently, the period transfer matrix
has determinant one and eigenvalue $e^{i\phi}$, hence trace
$2\cos\phi$. Its trace agrees with $\Delta$ on the band interiors,
and therefore identically.

The two roots of equal rank at levels zero and one are endpoints of
a single band, including closed gaps. Its width for band $j$ from the
right is at most
\[
 2^{1-2/k}\big(\cos((j-1)\pi/k)-\cos(j\pi/k)\big)
\]
by \cite[Theorem~1.2, (1.7)]{ShamisSodin}, since the geometric mean of
the positive off-diagonal entries is $4^{-1/k}$. Taking the maximum over
$j$ gives \eqref{eq:axis-band}. Equality is attained simultaneously on
all bands by the monic polynomial
$P(X)=(1+T_k(X/(2\cdot4^{-1/k})))/2$. Its interior band endpoints
occur twice, one copy in each adjacent band.
\end{proof}

This is the sharp real-root comparison needed in the repeated-angle
analysis.

A related comparison uses a different normalization. By Newton's
identities the two multisets of roots have the same first $k-1$ power
sums. Werby \cite[Theorem~1.1 and Corollary~1.2]{Werby} bounds the gap between their maxima by the
diameter of the union times $\sin^2(\pi/(2k))$. After an affine change
of variable the equality configuration has the same alternating
Chebyshev points, with interior points counted twice. Here the vertical
level difference is prescribed and all ordered roots matter. Even for
$P(X)=X^2-R^2$ the diameter at levels zero and one grows without bound
as $R\to\infty$, while the gap between the largest roots tends to zero.

\par\medskip\noindent\begin{minipage}{\linewidth}\footnotesize
\textbf{AI assistance disclosure.} AI assistance was used in mathematical exploration, proof checking, literature search and drafting.
\end{minipage}\par

\end{document}